\documentclass[11pt,reqno]{amsart}
\usepackage{amssymb,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[a4paper,textwidth=148mm,textheight=231mm,centering,headsep=7mm]{geometry}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Algebraic relations among values of Morita's p-adic gamma function},
 pdfauthor={Liam Price},
 pdfsubject={A p-adic Lang--Rohrlich theorem for Morita gamma values}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newtheorem*{mainthm}{Theorem A}
\newtheorem*{single}{Corollary B}
\newtheorem*{levelthm}{Theorem C}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\B}{\overline{\mathbb Q}}
\newcommand{\Qp}{\mathbb Q_p}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\bQp}{\overline{\mathbb Q_p}}
\newcommand{\Ga}{\Gamma_p}
\newcommand{\gm}{\mathbb G_m}
\newcommand{\VZ}{V_{\Z}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\crys}{\mathrm{cris}}

\newcommand{\dd}{\mathrm d}
\newcommand{\cT}{\mathcal T}
\newcommand{\cL}{\mathcal L}
\newcommand{\cJ}{\mathcal J}
\newcommand{\hI}{h_{\infty}}
\newcommand{\kt}{^{\otimes K}}
\newcommand{\vp}{v_p}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\MT}{MT}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Jac}{Jac}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\spc}{sp}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\string:#1}}
\title[Algebraic relations among $p$-adic gamma values]
 {Algebraic relations among values of\\ Morita's $p$-adic gamma function}
\author{Liam Price}
\date{December 28, 2026}
\begin{document}
\begin{abstract}
We prove the $p$-adic analogue of the Lang--Rohrlich conjecture for
Morita's gamma function.
For $x_1,\ldots,x_m\in N^{-1}\Z$ with $p\nmid N$, the transcendence
degree of the values $\Ga(x_j)$ equals the rank of the matrix
$D=(\{tx_j\}-\{ptx_j\})_{t,j}$, where $t$ ranges over $(\Z/N\Z)^\times$.
The integral kernel of $D$ indexes binomial generators for the ideal
of relations over $\B$. In particular, $\Ga(x_j)$ is algebraic if and
only if the reduced denominator of $x_j$ divides $p-1$.
\end{abstract}
\maketitle
\markboth{Morita's gamma function and crystalline Frobenius}
{Algebraic relations among $p$-adic gamma values}

\section{Introduction}\label{sec:intro}

Fix a prime $p$. Morita's gamma function \cite{M} is the continuous
function $\Ga\colon\Zp\to\Zp^\times$ determined on positive integers by
\[
 \Ga(n)=(-1)^n\prod_{\substack{1\le j<n\\p\nmid j}}j .
\]
The Gross--Koblitz formula \cite{GK,Robert} expresses certain products
of its values as algebraic numbers. In particular, $\Ga(a/b)$ is
algebraic when $b\mid p-1$. Can one recognize every algebraic value
this way? More generally, do the functional equations and Gauss sums
account for every polynomial relation among rational special values?

Chang, Wei and Yu \cite[\S1]{CWY} posed this $p$-adic analogue of the
Lang--Rohrlich question and proved a counterpart for arithmetic gamma
values over a function field. Ogus's $p$-adic Chowla--Selberg formula
\cite{Ogus} relates the characteristic-zero question to Frobenius
on Fermat Jacobians. Here the arguments belong to
$\Q\cap\Zp$ and the ground field has characteristic zero. The distinction
between a relation and a relation up to an algebraic factor is essential
even for the three values at $1/7,2/7,3/7$ when $p=2$.

\subsection{The classification}
Fix an embedding $\B\hookrightarrow\bQp$. Everywhere below, algebraic
means algebraic over $\Q$. For $x_1,\ldots,x_m\in\Q\cap\Zp$ choose
$N\ge1$ prime to $p$ with $Nx_j\in\Z$. Put
\[
 G_N=(\Z/N\Z)^\times,\qquad \{y\}=y-\lfloor y\rfloor,\qquad
 d_x(t)=\{tx\}-\{ptx\}\quad(t\in G_N).
\]
At level one we use the trivial group. Define
\begin{equation}\label{eq:matrix}
 D=(d_{x_j}(t))_{t\in G_N,\,1\le j\le m},\qquad
 \Lambda_D=\ker(D\colon\Z^m\longrightarrow\Q^{G_N}).
\end{equation}
The entries depend only on the residue classes of the $x_j$ modulo
$\Z$. Increasing $N$ to a multiple only repeats rows, since the map
on unit groups is surjective by the Chinese remainder theorem.

\begin{mainthm}[$p$-adic Lang--Rohrlich theorem]
Let $x_1,\ldots,x_m\in\Q\cap\Zp$ and let $D$ be the matrix
in \eqref{eq:matrix}. Write $g_j=\Ga(x_j)$ and
$g^a=\prod_jg_j^{a_j}$ for $a\in\Z^m$. Then
\begin{equation}\label{eq:A}
 \boxed{\displaystyle \trdeg_{\B}\B(g_1,\ldots,g_m)=\rank_{\Q}D.}
\end{equation}
For each $a\in\Z^m$, the product $g^a$ is algebraic if and only if
$a\in\Lambda_D$. In $\B[X_1,\ldots,X_m]$ the ideal of all relations is
\begin{equation}\label{eq:ideal}
 \ker(\operatorname{ev}_g)=
 \bigl(X^{a^+}-g^aX^{a^-}\ \big|\ a\in\Lambda_D\bigr),
 \qquad a_j^\pm=\max(\pm a_j,0).
\end{equation}
\end{mainthm}

\begin{single}[Individual values]
For integers $a,b$ with $(a,b)=1$, $b>0$ and $p\nmid b$,
\[
 \boxed{\displaystyle \Ga(a/b)\in\B\quad\Longleftrightarrow\quad b\mid p-1.}
\]
In particular the only rational $2$-adic integers with algebraic
$\Gamma_2$-value are the ordinary integers.
\end{single}
\begin{proof}
The column for $x=a/b$ vanishes at $1$ exactly when
$(p-1)x\in\Z$. This makes it vanish at every row. Otherwise the
one-column matrix has rank one. Apply Theorem~A.
\end{proof}

For $N\ge3$ set $h_N=\ord_N(p)$ and
\begin{equation}\label{eq:r}
 r_N=
 \begin{cases}
 \varphi(N)/2,&-1\in\langle p\rangle\subseteq G_N,\\
 \varphi(N)/2-\varphi(N)/(2h_N),&-1\notin\langle p\rangle .
 \end{cases}
 \qquad r_1=r_2=0 .
\end{equation}
\begin{levelthm}[Complete levels]
For every $N\ge1$ prime to $p$,
\[
 \trdeg_{\B}\B\bigl(\Ga(a/N)\mid a\in\Z\bigr)=r_N .
\]
Modulo algebraic factors, all multiplicative relations are generated
over $\Q$ by translation, reflection, distribution and Frobenius orbit
products. Over $\Z$ one takes the saturation of these relations.
\end{levelthm}

\subsection{Scope and method}
For example, at $p=2$ put $A=\Gamma_2(1/7)$, $B=\Gamma_2(2/7)$ and
$C=\Gamma_2(3/7)$. The identity $AB=uC$ with $u^2-u+2=0$ follows
from a Gauss sum. Theorem~A shows that $A$ and $B$ are algebraically
independent and that $AB=uC$ generates the full ideal of relations
over $\B$.

In Section~\ref{sec:symbols} we prove the upper bound and reduce
Theorem~A to the lower bound at a complete level. In
Sections~\ref{sec:fermat} and~\ref{sec:mt} we identify the rank of
the full matrix with the dimension of the orbit of crystalline
Frobenius under the Mumford--Tate torus. This reduces the problem to
the matrix bound of Theorem~\ref{thm:cm}.

The calculation in Section~\ref{sec:extract} cancels a change of
period frame one entry at a time. We then use the two parts of
Lemma~\ref{lem:grids} in turn. The first lets us choose subgroups
with prescribed projection properties in Section~\ref{sec:groups}.
The second rules out the polynomial tensor that a failure of the
lower bound would produce in Section~\ref{sec:finish}. We prove
Lemma~\ref{lem:grids} in Section~\ref{sec:analysis} by adapting the
trace and interpolation estimates of Fan and Wan \cite{FW} to
products of torsion grids and to nonordinary reduction.

\section{The space of formal relations}\label{sec:symbols}

Write $U_N=N^{-1}\Z/\Z$ and use additive notation for the
multiplicative quotient
\[
 \mathcal P=\bQp^\times/\B^\times,\qquad \gamma(x)=[\Ga(x)] .
\]
It is uniquely divisible. Indeed roots exist in $\bQp$, and any root
of an algebraic number is algebraic. In particular $\mathcal P$ is a
$\Q$-vector space.

\subsection{The four families of identities}
For odd $p$ the product of the units modulo $p^a$ equals $-1$,
by pairing inverses. For $p=2$ and $a\ge3$ the four self-inverse
classes are $\pm1$ and $\pm(1+2^{a-1})$, with product $1$.
Consequently $\Ga(n+p^a)\equiv\Ga(n)\pmod{p^a}$ in both cases.
This proves uniform continuity on positive integers and hence existence
and uniqueness of the extension to $\Zp$. Taking $n=p^a$ in the
defining product and passing to the limit gives $\Ga(0)=1$. The
consecutive quotient extends by continuity to
\begin{equation}\label{eq:ratio}
 \frac{\Ga(x+1)}{\Ga(x)}=
 \begin{cases}-x,&x\in\Zp^\times,\\-1,&x\in p\Zp.\end{cases}
\end{equation}
The product $\Ga(x)\Ga(1-x)$ is a sign. Its quotient
at $x+1$ and $x$ is $-1$ on units and $1$ on nonunits, and the assertion
follows from the value at $0$ by continuity. Thus
\[
 \gamma(x+1)=\gamma(x),\quad \gamma(0)=0,\quad
 \gamma(-x)=-\gamma(x) \qquad (x\in\Q\cap\Zp).
\]
For $c\ge1$ prime to $p$, put
\[
 B_c(x)=\Ga(x)^{-1}\prod_{j=0}^{c-1}\Ga((x+j)/c).
\]
Reflection gives $B_c(0)\in\B^\times$. By \eqref{eq:ratio} the
consecutive quotient is $c^{-1}$ on units and $1$ elsewhere. Hence
\[
 B_c(n)=B_c(0)c^{-b(n)},\qquad b(n)=n-\lceil n/p\rceil\quad(n\ge0).
\]
Along nonnegative integers tending $p$-adically to $x$, the exponents
tend to $x-(x+u)/p$, where $0\le u<p$ represents $-x$ modulo $p$.
Choose $e>0$ with $c^e\in1+p^2\Zp$. On taking the $e$-th power the
limit of the exponential is continuous in its exponent, including
at $p=2$. Clearing the denominator of the rational limit shows that
$B_c(x)$ is algebraic. Consequently
\begin{equation}\label{eq:dist}
 \gamma(x)=\sum_{j=0}^{c-1}\gamma((x+j)/c).
\end{equation}
Finally, if $p^hx=x$ in $U_N$, the Gross--Koblitz formula
\cite{GK,Robert} gives
\begin{equation}\label{eq:norm}
 \sum_{j=0}^{h-1}\gamma(p^jx)=0.
\end{equation}
Indeed for $x\ne0$ take $a=(p^h-1)\{x\}$. The product is a Gauss
sum divided by $-\pi_p^{s_p(a)}$, with $\pi_p^{p-1}=-p$ and $s_p$
the base-$p$ digit sum. The compatible additive character uses a
primitive root $\zeta_p\equiv1+\pi_p\pmod{\pi_p^2}$. Section~\ref{sec:fermat} gives a separate
proof of algebraicity.

\subsection{Odd functions}
For $x\in U_N$ define $f_0=0$ and $f_x(t)=\{tx\}-1/2$ if $x\ne0$.
Let $\mathcal U_N$ be the rational space generated by symbols $[x]$
for $x\in U_N$, subject to
\[
 [0]=0,\qquad [-x]=-[x],\qquad
 [x]=\sum_{\substack{y\in U_N\\cy=x}}[y]
 \quad(c\mid N,\ x\in cU_N).
\]
\begin{lemma}\label{lem:odd}
The map $[x]\mapsto f_x$ identifies $\mathcal U_N$ with the odd
$\Q$-valued functions on $G_N$. After imposing the orbit sums
\eqref{eq:norm}, the map $[x]\mapsto d_x$ identifies the quotient
with the span of the columns in \eqref{eq:matrix} at the full level.
\end{lemma}
\begin{proof}
Summing the fractional parts on a progression of step $1/c$ proves
distribution for $x\ne0$. At $0$ pair opposite terms. Units permute
the preimages, so the map is equivariant for the unit action.

Extend scalars to $\C$ and fix an odd character $\chi$ of conductor
$f$. Reflection excludes all even characters. The symbols of exact
denominator $d\mid N$ form one orbit. Their $\chi$-projection vanishes
unless $f\mid d$, and otherwise is generated by the projection of
$[1/d]$. For $f\mid d$ and a prime $\ell$ with $d\ell\mid N$, distribute
$[1/d]$ over $(1+jd)/(d\ell)$ for $0\le j<\ell$. The numerators giving
exact denominator $d\ell$ are $1$ modulo $f$, so the corresponding
projections all equal that of $[1/(d\ell)]$. There are $\ell$ such
terms if $\ell\mid d$ and $\ell-1$ otherwise. Any remaining term has
denominator $d$. Induction from $f$ gives multiplicity at most one.

The Fourier coefficient of $f_{1/f}$ at $\chi$ is a nonzero multiple
of $\sum_{a=1}^f a\overline{\chi_0}(a)/f$, where $\chi_0$ is the
primitive character inducing $\chi$ (up to conjugation according to
the action). This sum is nonzero by the Dirichlet functional equation
at zero and nonvanishing at one for a nontrivial primitive odd character.
Every odd character therefore occurs. Descent gives the first assertion.

If $(Pf)(t)=f(pt)$, then $d_x=(1-P)f_x$. Averaging over $\langle
p\rangle$ projects onto $\ker(1-P)$. Applied to a generator, it gives the corresponding orbit sum
divided by the length of the orbit. This proves the second assertion.
\end{proof}

\begin{prop}\label{prop:upper}
The full column rank is $r_N$. For every sublist the lattice $\Lambda_D$
gives algebraic products, and its rank complement $\rank_{\Q}D$ bounds
the transcendence degree from above.
\end{prop}
\begin{proof}
For $N\ge3$ there are $\varphi(N)/2$ odd characters. Those removed by
$1-P$ are the odd characters on $G_N/\langle p\rangle$. There are none
if $-1$ dies in this quotient, and half the characters of the quotient
otherwise. The small levels have only zero columns. By the four families
of identities the map to $\mathcal P$ factors through the quotient of
Lemma~\ref{lem:odd}. This proves the product assertion. Choose a basis
of the columns from the sublist. Clearing denominators expresses a
positive power of every remaining value as an algebraic factor times a
Laurent monomial in the chosen values.
\end{proof}

\begin{prop}\label{prop:one}
If the transcendence degree at level $N$ is at least $r_N$, then all
conclusions of Theorems~A and~C hold at that level and for every sublist.
\end{prop}
\begin{proof}
Extend independent columns in a sublist to a full column basis. The
corresponding $r_N$ values generate the full field up to algebraic
extension. They must therefore be algebraically independent. This proves
\eqref{eq:A}. The span of the gamma classes has dimension at least the
transcendence degree, by the same clearing of denominators. Hence the
map from the column span to these classes is injective. This proves
the converse for products and identifies the saturated relation lattice.

The subgroup of $\mathcal P$ generated by $g_1,\ldots,g_m$ is finitely
generated and torsion free. Lift a $\Z$-basis to Laurent monomials in
the $g_j$. The lifts are algebraically independent by their number and
the field comparison. Monomials whose values have distinct classes
are thus linearly independent over $\B$. In any polynomial relation
group the terms by class and choose a representative $X^v$ in each
group. Subtract multiples of $X^u-g^{u-v}X^v$ to reduce that group to
one term. Its coefficient must vanish. Each difference is a monomial
multiple of a generator of \eqref{eq:ideal}, by removing the common
monomial. This proves the assertion in the polynomial ring itself.
\end{proof}

\section{Frobenius coefficients on a Fermat curve}\label{sec:fermat}

Assume $N\ge3$ and $p\nmid N$. Let $X_N$ be the smooth projective
curve $x^N+y^N=1$ and $A=\Jac(X_N)$. Both have good reduction at $p$.
Use the indices and differentials
\[
 I=\{(r,s)\mid 1\le r,s<N,\ r+s\ne N\},\qquad
 \eta_{r,s}=x^ry^{s-N}\,\frac{\dd x}{x}.
\]
Unit multiples of indices are reduced in each coordinate to the least
positive representative. We use the $p$-power Frobenius $F$ of the
special fibre over $\F_p$. It acts linearly on crystalline cohomology
over $\Qp$. We identify this cohomology with de Rham cohomology by
smooth proper comparison.

\begin{lemma}\label{lem:forms}
The $\eta_i$ give a basis of $H^1_{\dR}(X_N/\Q)$. The holomorphic
part has basis $r+s<N$, and
\[
 F^*\eta_i=\alpha_i\eta_{pi},\qquad \alpha_i\in\Qp^\times .
\]
\end{lemma}
\begin{proof}
The equation $x^{N-1}\dd x=-y^{N-1}\dd y$ gives regularity at $y=0$.
At infinity the order is $N-r-s-1$, with subsequent terms spaced by $N$,
so all residues vanish. The forms define classes of the second kind.
On the real arc from $(0,1)$ to $(1,0)$ the integral is
$N^{-1}\mathrm B(r/N,s/N)$, with $\mathrm B$ the Euler beta function.
If $R_x,R_y$ multiply the two coordinates by a primitive $N$-th
root of unity, applying $(1-R_x)(1-R_y)$ to the arc gives a closed
cycle. Its integral is the same nonzero number times two nonzero
cyclotomic factors. The classes thus occupy distinct nonzero character
lines of the rotations. Their number is $(N-1)(N-2)$, twice the genus.
The regular forms give half of them. The identity $F R=R^p F$ for
each rotation gives the permutation after scalar extension. The basis
and the Frobenius operator descend to $\Qp$.
\end{proof}

\begin{prop}\label{prop:coeff}
Let $i=(r,s)$, $a=r/N$, $b=s/N$, $a'=\{pa\}$ and $b'=\{pb\}$.
In $\mathcal P$ one has
\begin{equation}\label{eq:coeff}
 [\alpha_i]=\gamma(a'+b')-\gamma(a')-\gamma(b').
\end{equation}
\end{prop}

The computation is related to Coleman's formula as presented in
\cite[Lemma 4.1]{Kashio}. We give a coefficient argument for all primes
using only Morita's function on $\Zp$.

\begin{proof}
Put $c_b(k)=\prod_{j=1}^k(j-b)/j$ with $c_b(0)=1$. Near $(0,1)$,
\[
 \eta_i=\sum_{k\ge0}c_b(k)x^{r+Nk}\,\frac{\dd x}{x}.
\]
On the $p$-adic completion of the affine open with $y$ invertible,
a lift of Frobenius is
\[
 x\longmapsto x^p,\qquad
 y\longmapsto y^p\left(\frac{1-x^{pN}}{(1-x^N)^p}\right)^{1/N}.
\]
The unit inside the root is $1$ modulo $p$. Since $p\nmid N$, there
is a unique root congruent to $1$. This lift preserves the section
$(0,1)$.

The lifted pullback of $\eta_i$ minus $\alpha_i\eta_{pi}$ is exact in
the completed de Rham complex after inverting $p$. Indeed, its
crystalline class is the restriction of zero on the proper curve,
and the affine comparison computes the complex on global sections
\cite[Theorem 3.6 and Corollary 3.8]{BdJ}. Restrict a primitive to the
section. Its coefficients have a common bounded denominator, because
the integral completed ring maps to $\Zp[[x]]$. This extra bound is the
reason to take the primitive on the affine completion.

Put $u=\lfloor pa\rfloor$, $v=\lfloor pb\rfloor$, $l=pk+u$. At the
exponent $p(r+Nk)$ the derivative of the primitive gives
\begin{equation}\label{eq:bounded}
 \vp\bigl(pc_b(k)-\alpha_i c_{b'}(l)\bigr)
 \ge 1+\vp(r+Nk)-C_0
\end{equation}
with $C_0$ independent of $k$. To use this estimate we control the
valuation of the second coefficient.

\smallskip
\noindent\emph{Splitting the products.}
Let $\delta=\lfloor(u+v)/p\rfloor$. Then
\begin{equation}\label{eq:split}
 c_{b'}(l)=p^\delta(k+1-b)^\delta c_b(k)
 \frac{\Ga(l+1-b')\Ga(1)}{\Ga(1-b')\Ga(l+1)} .
\end{equation}
In the numerator the factors divisible by $p$ occur at $j+v\equiv0
\pmod p$ and have product $p^{k+\delta}\prod_{h=1}^{k+\delta}(h-b)$.
The corresponding denominator is $p^k k!$. Equation~\eqref{eq:ratio}
evaluates the remaining factors, with cancelling signs.

Set
\[
 a_j=\{p^ja\},\quad b_j=\{p^jb\},\quad k_j=p^ja-a_j,\quad
 \epsilon_j=\lfloor a_j+b_j\rfloor,\quad
 H_j=\epsilon_j\vp(1-a_j-b_j).
\]
Let $u_j,v_j,\delta_j$ be defined as above from $a_j,b_j$. No sum
$a_j+b_j$ equals one. We claim
\begin{equation}\label{eq:telescope}
 \delta_j\bigl(1+\vp(1-a_j-b_j)\bigr)=\epsilon_j+H_j-H_{j+1}.
\end{equation}
In fact $s_j=a_j+b_j-1$ satisfies
$s_{j+1}=ps_j+p-1-u_j-v_j$. If $u_j+v_j=p-1$, the sign persists
and the valuation increases by one. Otherwise $s_{j+1}$ is a unit.
In this second case $\epsilon_j=\delta_j$, both being one for
$u_j+v_j\ge p$ and zero for $u_j+v_j\le p-2$. This proves the claim.

Since $k_{j+1}=pk_j+u_j$ and
$k_j+1-b_j=p^ja+1-a_j-b_j$, periodicity gives
$\vp(k_j+1-b_j)=\vp(1-a_j-b_j)$ for all sufficiently large $j$.
Taking valuations in \eqref{eq:split} and summing
\eqref{eq:telescope} yields
\begin{equation}\label{eq:slope}
 \vp(c_{b_m}(k_m))=\sum_{0\le j<m}\epsilon_j+O(1).
\end{equation}

\smallskip
\noindent\emph{Passage to the limit.}
If the orbit of $i$ contains a holomorphic index, the mean $\theta$
of the periodic sequence $\epsilon_j$ is less than one. Take $m$ through
multiples of $h_N$ and use $k=k_m$. Then $r+Nk=p^mr$ and
$l=k_{m+1}$. The valuation lost on dividing \eqref{eq:bounded} by
$c_{b'}(l)$ is $m\theta+O(1)$ by \eqref{eq:slope}. Hence
\[
 \alpha_i=\lim_m\frac{pc_b(k_m)}{c_{b'}(k_{m+1})}
 =p^{1-\delta}(1-a-b)^{-\delta}
 \frac{\Ga(1-b')\Ga(1-a')}{\Ga(1)\Ga(1-a'-b')}.
\]
Here $k_m\to-a$ and $k_{m+1}\to-a'$ in $\Zp$. Reflection gives
\eqref{eq:coeff}. If all indices on the orbit are nonholomorphic, the
opposite index $-i$ is holomorphic. The cup product pairs opposite
lines perfectly and Frobenius multiplies it by $p$. Thus
\[
 \alpha_i\alpha_{-i}
 =p\frac{\langle\eta_i,\eta_{-i}\rangle}
           {\langle\eta_{pi},\eta_{-pi}\rangle}\in\Q^\times .
\]
Negating \eqref{eq:coeff} for $-i$ proves it for $i$ as well.
\end{proof}

\begin{cor}\label{cor:span}
The classes $[\alpha_i]$ and the classes $\gamma(x)$, $x\in U_N$,
span the same rational subspace of $\mathcal P$. Their fields over
$\B$ have the same algebraic closure inside $\bQp$.
\end{cor}
\begin{proof}
One inclusion is \eqref{eq:coeff}. Modulo the span of the left sides
the map $x\mapsto\gamma(x)$ becomes additive on $U_N$, since multiplication
by $p$ permutes the indices and the zero cases follow from reflection.
A finite group has zero image in a rational vector space. Clear
denominators to obtain the field assertion.
\end{proof}

The product of the $\alpha_i$ around $h_N$ successive steps is an
eigenvalue of $F^{h_N}$ and is algebraic by the characteristic polynomial
of Frobenius. Summing \eqref{eq:coeff} around the orbit and repeating
the same additivity argument proves \eqref{eq:norm}, first for $h_N$
and then for shorter periods by division. This proof uses no Gauss sum.

\section{The torus dimension and the required lower bound}\label{sec:mt}

Let $H=H_1(A(\C),\Q)$ and $n=\dim H$. The image $E$ of the rational
group algebra of the two rotations is commutative semisimple of
dimension $n$, by Lemma~\ref{lem:forms}. Its action on $H$ is free of
rank one. The rotation endomorphisms are defined over $\B$. The
Mumford--Tate group $T=\MT(A)$ centralizes them, hence lies in
$E^\times$ and is a torus. Here and below $E^\times$ as an algebraic
group denotes the group of units of the finite \'etale algebra $E$.

On the lines of $H_{\B}$ dual to the differential basis write $\chi_i$
for the characters of $T$. These labels are determined by the rotation
eigenvalues, so the Galois action on them is the simultaneous unit action.
Covariant Frobenius permutes the labels by $\pi(i)=p^{-1}i$, since
its matrix is the transpose of the cohomological matrix.

\begin{lemma}\label{lem:dimension}
The image of $T_{\B}$ under the list $(\chi_i/\chi_{\pi(i)})_{i\in I}$
has dimension $r_N$.
\end{lemma}
\begin{proof}
The conjugates of the Hodge cocharacter generate the torus. Up to a
common sign and inversion of all row indices, their exponents on the
line $i=(r,s)$ are
\[
 c_i(t)=\mathbf 1_{\{ta\}+\{tb\}<1}
       =\tfrac12-f_a(t)-f_b(t)+f_{a+b}(t),
 \qquad a=r/N,\quad b=s/N .
\]
The first equality uses the holomorphic indices. The second follows
by distinguishing a carry in the fractional parts. Pairing with these
cocharacters detects the rank of any list of characters. Reindexing
and negating replaces $c_i-c_{\pi(i)}$ by
\[
 c_i-c_{pi}=-d_a-d_b+d_{a+b}.
\]
These differences span the full column space. In the quotient by their
span the rule $a\mapsto d_a$ is additive on $U_N$, since $d_0=0$ and
$d_{-a}=-d_a$. Apply the finite-group argument and
Proposition~\ref{prop:upper}.
\end{proof}

\subsection{A general matrix statement}
We now allow $A/\B$ to be any principally polarized CM abelian variety
of positive dimension with good reduction at a fixed place above $p$.
Let $H$ be its rational Betti homology and $H_D$ its de Rham homology,
identified with the Lie algebra of its universal vector extension
$A^\natural$. Choose a commutative semisimple $E\subset\End^0(A)$
of dimension $n=2\dim A$. The faithful module $H$ has rank one over
$E$ by dimension. Comparison gives the same multiplicities for $H_D$,
so choose an algebraic $E$-linear isomorphism $e\colon H_{\B}\to H_D$.
Set
\[
 \mathcal D=\End^0(A_s),\qquad
 R_p(t)=e^{-1}\spc^{-1}t_{\crys}\spc\, e \quad(t\in\mathcal D).
\]
The fibre $A_s$ is geometric, the involution $*$ is Rosati adjunction,
and $\spc$ denotes comparison from de Rham to crystalline homology
after extending scalars. All data may be taken over finite extensions.
Specialization embeds $E$ in $\mathcal D$, and $R_p$ restricts to the
given action of $E$. Fix a rational basis of $H$ for matrix entries.

\begin{theorem}[CM matrix bound]\label{thm:cm}
Let $F_1,\ldots,F_b\in\mathcal D^\times$
normalize $E$ and satisfy $F_\nu^*F_\nu\in\Q^\times$. Write $\pi_\nu$
for the permutations of split primitive idempotents determined by
$F_\nu e_i F_\nu^{-1}=e_{\pi_\nu(i)}$. Let $\chi_i$ be the characters
on the split lines of $T=\MT(A)$. Then
\begin{equation}\label{eq:cm}
 \underbrace{\trdeg_{\B}\B\bigl((R_p(F_\nu))_{\nu=1}^b\bigr)}_{z}
 \ \ge\
 \underbrace{\dim\im\left(T_{\B}
 \xrightarrow{(\chi_i/\chi_{\pi_\nu(i)})_{\nu,i}}
 \prod_{\nu,i}\gm\right)}_{h}.
\end{equation}
The field on the left is generated by all matrix entries.
\end{theorem}

Theorem~\ref{thm:cm} has no unramifiedness assumption on $E$.
For a CM elliptic curve at the ramified prime $3$ this has a
consequence at variance with \cite[Example 7.1]{AF}.
Appendix~\ref{sec:ramified} identifies a discrepancy in the
calculation cited there and derives the predicted transcendence
degree in that example directly from \cite[Proposition 3.7]{FW}.
The Fermat application below uses only an algebra split over
$\Q(\mu_N)$, which is unramified at $p$ since $p\nmid N$.

\begin{proof}[Deduction of the classification from Theorem~\ref{thm:cm}]
Use the Fermat Jacobian and the single endomorphism $F$. The canonical
principal polarization is defined over $\F_p$, so $F^*F=[p]$ by the
Verschiebung identity, where $*$ now denotes adjunction. The rotations
give the normalizer condition. An algebraic change of basis identifies
$R_p(F)$ with the transpose of the matrix in Lemma~\ref{lem:forms}.
Theorem~\ref{thm:cm} and Lemma~\ref{lem:dimension} therefore yield
$\trdeg_{\B}\B((\alpha_i)_i)\ge r_N$. Apply Corollary~\ref{cor:span}
and Proposition~\ref{prop:one}. Translation and reflection settle
$N=1,2$. This gives Theorems~A and~C, and the proof of Corollary~B
was given in Section~\ref{sec:intro}.
\end{proof}

\section{Extracting matrix entries by isogenies}\label{sec:extract}

We work in the general setting of Theorem~\ref{thm:cm}. Let
$Z$ be the reduced $\B$-Zariski closure of the point
$(R_p(F_\nu))_\nu$ in $(\GL_n)^b$. Equivalently its ideal consists of
all regular functions over $\B$ vanishing at this point. It has dimension
$z$. Since $R_p$ is the given representation on $E$, every point of $Z$
has the prescribed monomial pattern in split coordinates. Indeed the
intertwining equations with each element of a rational basis of $E$
are defined over $\Q$. They hold on every coefficient conjugate of $Z$.

\subsection{A simultaneous tensor identity}
\begin{lemma}\label{lem:cayley}
There is a finite set $\cT$ of isogenies of $A_s$ containing $1$, with
$t^*t=[m_t]$ and $p\nmid m_t$, and rational coefficients $c_{\nu t}$
such that in $\mathcal D\otimes_{\Q}\mathcal D$
\begin{equation}\label{eq:cayley}
 \sum_{t\in\cT}c_{\nu t}\,t^{-1}\otimes t
       =F_\nu^{-1}\otimes F_\nu,\qquad
 \sum_{t\in\cT}c_{\nu t}=1 .
\end{equation}
\end{lemma}
\begin{proof}
Choose a finite field of definition of the polarized fibre and all
its endomorphisms. On a rational Tate module away from $p$, Tate's
theorem \cite{Tate} identifies the endomorphism algebra with the
centralizer of the corresponding semisimple Frobenius. After extending
scalars this is a product of full matrix algebras on eigenspaces.
The alternating pairing pairs the eigenspaces for $\lambda$ and
$q/\lambda$, where $q$ is the field size. The isometry group
$\{v\in\mathcal D^\times\mid v^*v=1\}$ is therefore geometrically a
product of general linear groups for paired distinct eigenvalues and
symplectic groups for self-paired ones. In particular it is connected.

The Cayley map $X\mapsto(1-X)(1+X)^{-1}$ on skew-adjoint elements
is birational onto an open subset of this group. Rational $X$
sufficiently close to zero at $p$ are Zariski dense and give isometries
integral at $p$ in $\End(A_s)\otimes\Zp$. Clearing their denominators by
integers prime to $p$ gives the required isogenies, without changing
$v^{-1}\otimes v$. The map to this tensor is regular on the group.
Over $\B$ each $F_\nu$ can be rescaled to an isometry. Its tensor
therefore belongs to the scalar extension of the rational span just
constructed. Since the tensor is rational, linear descent puts it in
that span over $\Q$. Take a finite union of lists and add $1$.
Multiplication of the factors gives the second identity.
\end{proof}

In particular, for any representation $\rho$ of $\mathcal D$, any
linear map $R$ from $\mathcal D$ to a matrix space and a compatible
matrix $M$, the identity gives
\begin{equation}\label{eq:linear}
 \sum_t c_{\nu t}\rho(t)^{-1}M R(t)
       =\rho(F_\nu)^{-1}M R(F_\nu).
\end{equation}
The freedom to use a merely linear $R$ will allow the unknown period
coordinates away from $F_1,\ldots,F_b$ to vary.

\subsection{Two sets of division points}
Lift $\ker t$ through the good model of $A$. This is possible after
a finite extension by the equivalence on prime-to-$p$ torsion. The
quotient is an isogeny $a_t\colon A\to A_t$ with $a_1=1$.
Identify $(A_t)_s$ with $A_s$ so that the reduction of $a_t$ is $t$.
The kernel on $A_s[m_t]$ is maximal isotropic for the Weil pairing,
by $t^*t=[m_t]$. This property lifts on the finite \'etale group.
For clarity, on the complex torus let $\mathcal B$ be the integral
homology lattice and $\mathcal B'$ the overlattice representing this
quotient. If $\psi$ is the original Riemann form, isotropy says
$m_t\psi$ is integral on $\mathcal B'$. Its determinant there is
$m_t^{2\dim A}/[\mathcal B':\mathcal B]^2=1$ by maximality.
Thus it gives a principal polarization on $A_t$ pulling back to $m_t$
times the original polarization. This homomorphism is defined over a
finite extension by rigidity. Its reduction is the prescribed
polarization because pullback by $t$ is injective on rational
homomorphisms. These are identifications of polarized special fibres.

Fix a number field $L_0$ containing $\sqrt{-1}$ and the algebraic data
and a place $v_0\mid p$. We may enlarge it finitely before varying any
division level. Define
\[
 \VZ=\Z\oplus\bigoplus_{t\in\cT} H_1(A_t(\C),\Z)^n,\qquad
 V=\VZ\otimes\Q,\qquad d=\rank\VZ.
\]
Use integral Betti bases. A list of $n$ columns in a slot is written
$Y_t$ after applying $a_{t,B}^{-1}$ on the left, where $B$ denotes
Betti realization. These rational changes have fixed denominators.
The first coordinate $x$ is free. In de Rham coordinates take
\[
 e_*=(1,(a_{t,D}e)_t),\qquad \tau=2\pi\sqrt{-1}.
\]
The period matrix $C_\infty$ is the direct sum of $1$ and the period
matrices of $A_t^\natural$, repeated on the columns. In normalized
Betti coordinates the vector $w_\infty=\tau C_\infty^{-1}e_*$ is
\begin{equation}\label{eq:w}
 w_\infty=(\tau,(S_\infty)_t),\qquad
 S_\infty=\tau\Omega_A^{-1}e\in(E\otimes\C)^\times .
\end{equation}
Indeed $\Omega_A$ sends Betti homology to de Rham homology by integration
and both comparison and $e$ intertwine the $E$-actions. Their ratio
belongs to the centralizer of $E$, which is $E$ itself after base change.

At a division level $M$ prime to $p$ and all fixed isogeny degrees set
\[
 L_M=L_0\bigl(\mu_M,A[M],(A_t[M])_t\bigr).
\]
The original grid consists of $x=j_0/M$ for $0\le j_0<M$ and independent
$M$-torsion points on every copy of $A_t^\natural$. Its labels are
$\VZ/M\VZ$. Indeed the vector kernel has unique division by $M$, so
torsion lifts uniquely. The central grid uses $A^\natural$ in each
slot. At $v\mid v_0$ match torsion by equal specialization, then apply
an embedding $\sigma\colon L_M\hookrightarrow\C$ to the central
points. Write $A_{v,\sigma}$ for this change of labels. Its target
lattice uses the Betti homology $H^\sigma$ of $A^\sigma$ on the
abelian factors. It fixes $x$.

\begin{lemma}\label{lem:labels}
At every sufficiently large $\ell\mid M$, the normalized change of
abelian labels modulo $\ell$ has integral $\ell$-adic lifts of the form
\[
         Y_t\longmapsto u\,\rho_\ell(t)\,gY_t .
\]
Here $\rho_\ell$ is the action of $\mathcal D$ on the reference Tate
module, $g$ commutes with $E$, and $u$ intertwines the original and
$\sigma$-transported $E$-actions. Both $g$ and $u$ are common to all
slots.
\end{lemma}
\begin{proof}
Fix an embedding at the reference place above $v_0$ and use comparison
with the Betti marking. An embedding at $v$ is obtained by precomposition
with a Galois element over $L_0$. Its action $g$ on the Tate module
commutes with $E$ and is common to all slots since the $a_t$ are
defined over $L_0$. Specialization after $a_t$ at the reference place
is $\rho_\ell(t)$. Returning to the central labels contributes $g^{-1}$
on the left. Composing this inverse with a lift of $\sigma$ on the
central torsion gives $u$, with the claimed intertwining property by
functoriality. The same description works over $\Z_\ell$ away from
the fixed denominators and degrees.
\end{proof}

\subsection{Central subspaces}
Let $K_t$ be matrix variables from the de Rham homology of $A_t$ to
that of $A$. Write $K_\Gamma$ for their direct sum on all columns,
acting as $1$ on $x$. At the true parameter $\Gamma_*$ the blocks of $K_*=K_{\Gamma_*}$
are the crystalline comparisons between lifts of the common special fibre. Functoriality
of the reductions of $a_t$ gives
\[
 K_*e_*=(1,(eR_p(t))_t).
\]
For a positive integer $K$ define $W_D$ as the $\B$-span of the $K$-th
tensor powers of
\begin{equation}\label{eq:WD}
 (x,(eR(t))_t),\quad
 R\colon\mathcal D\longrightarrow\End(H_{\B})\ \text{$\Q$-linear},
 \quad R(1)=1,\quad (R(F_\nu))_\nu\in Z .
\end{equation}
Here $x$ varies over $\B$. The true tensor $(K_*e_*)\kt$ belongs
to the scalar extension of $W_D$. A linear equation on these powers
pulls back to a polynomial vanishing on the parameter variety and
thus vanishes after algebraically closed extension. Fix an algebraic
projector $P_D$ onto $W_D$.

At a complex embedding $\sigma$ put $D_\sigma=\tau$ on $x$ and
$D_\sigma=\tau\Omega_{A^\sigma}^{-1}$ on central columns. Define a
rational space $W_\sigma$ in the central Betti tensor power by spanning
the powers of
\begin{equation}\label{eq:Ws}
        (x,(L R(t))_t)
\end{equation}
where $L\colon H_{\B}\to H^\sigma_{\B}$ is any invertible intertwiner
for $E$ and $R$ satisfies the conditions of \eqref{eq:WD} with $Z$
replaced by $\sigma Z$. Include every coefficient conjugate of this
family and descend the invariant span to $\Q$. The equations of the
intertwiner are rational in the Betti markings. In particular,
\begin{equation}\label{eq:contain}
 D_\sigma\kt\,\sigma(W_D)\subset (W_\sigma)_{\C},
\end{equation}
since $\tau\Omega_{A^\sigma}^{-1}\sigma(e)$ is one such intertwiner
over $\C$. These spaces depend only on a fixed finite set of embeddings
for each $K$. The number of conjugate varieties can be bounded
independently of $K$ before choosing the projector.

\subsection{The polynomial that removes the frame}
Use the split lines of $E$. For an arbitrary original tuple put
\[
 s_i=(Y_1)_{ii},\qquad \Delta=\prod_i s_i,\qquad
 B_\nu=\sum_t c_{\nu t}Y_t .
\]
Consider the degree-$n$ polynomial $J\colon V\to\Q\oplus E^b$ defined by
\begin{equation}\label{eq:J}
 J(Y)=\left(\Delta,\,
     \left((B_\nu)_{ii}\prod_{j\ne\pi_\nu(i)}s_j\right)_{\nu,i}\right).
\end{equation}
It is rational. The diagonal projection to $E$ is given by the trace
pairing, and conjugation by each $F_\nu$ induces a rational automorphism
of $E$. The polynomial is defined also at singular matrices. On the
diagonal $Y_t=S\in E^\times$ its projective value is
\[
      [1:(S_i/S_{\pi_\nu(i)})_{\nu,i}].
\]
Under left multiplication of all rows by $T$, fixing $x$, its weights
are the determinant times $1$ and the indicated character ratios.
This holds on the whole domain because every diagonal entry gains
its row character.

Fix $k\ge2$ and put $K=nk$. Write $\cL=\VZ^{\otimes K}$ and let
$J_k$ be the rational linear map on $\cL_{\Q}$ obtained by polarizing
$J^{\otimes k}$ and precomposing with symmetrization. In particular
$J_k(w\kt)=J(w)^{\otimes k}$. Define
\[
 \hI=w_\infty\kt,\qquad
 D_k=\dim_{\C}\Span\{J_k(t\cdot\hI)\mid t\in T(\C)\}.
\]
For a rational subspace $W$ of a lattice tensored with $\Q$, write
$W_\ell$ for the reduction of its saturated lattice modulo $\ell$.

\begin{prop}\label{prop:two}
With $z,h$ as in \eqref{eq:cm}, there are bounds
\begin{equation}\label{eq:two}
 D_k\asymp k^h,\qquad
 \rank J_k\left((A_{v,\sigma}\kt)^{-1}(W_\sigma)_\ell\right)
 \le C_1k^z .
\end{equation}
The second holds for fixed $k$ at all sufficiently large $\ell\mid M$,
uniformly in $v,\sigma,M$. The constant $C_1$ is independent of $k$.
\end{prop}
\begin{proof}
All coordinates at \eqref{eq:w} are nonzero in \eqref{eq:J}. Its
projective orbit is a translate of the image torus in \eqref{eq:cm}.
The dimension of the span of its $k$-th powers is the Hilbert function
of the projective orbit closure. Its dimension as a variety is $h$,
giving the first bound.

For the second, work first in characteristic zero over
$\overline{\Q}_\ell$ with the lifts of Lemma~\ref{lem:labels}.
On pulling \eqref{eq:Ws} back, put $M_0=u^{-1}L$. Then
\[
 Y_t=g^{-1}\rho_\ell(t)^{-1}M_0R(t),\qquad
 Y_1=g^{-1}M_0,\qquad
 B_\nu=g^{-1}\rho_\ell(F_\nu)^{-1}M_0R(F_\nu)
\]
by \eqref{eq:linear}. Both $g$ and $M_0$ are diagonal. The two matrices
for $F_\nu$ are monomial with the same permutation. For $j=\pi_\nu(i)$
we obtain the cancellation
\begin{equation}\label{eq:cancel}
 \boxed{\displaystyle
 \frac{(B_\nu)_{ii}}{s_j}
   =\frac{g_j}{g_i}\frac{R(F_\nu)_{ji}}{\rho_\ell(F_\nu)_{ji}} .}
\end{equation}
Indeed the numerator on the left contains $(M_0)_j$, which occurs
also in $s_j$. This explains the permuted index in \eqref{eq:J}.

For each relabeling, the projective image is consequently contained
in a fixed invertible diagonal transform of the image of a conjugate
of $Z$ with a coordinate $1$ adjoined. The span of its $k$-th powers
has dimension $O(k^z)$ by the Hilbert polynomial of the projective
closure. The scalar $\Delta$ has no effect on the span. Sum over the
bounded number of conjugates. In integral bases of the saturated
lattices of $W_\sigma$ all larger minors vanish on the actual lifts.
Reducing those minors proves the stated estimate away from the fixed
denominators for this $k$.
\end{proof}

\section{Interpolation on division grids}\label{sec:grids}

We state the interpolation lemma for the two grids of
Section~\ref{sec:extract}. Its first assertion bounds the number
of complex embeddings at which a subgroup of the original grid
has large index after projection. Its second assertion concerns
polynomial interpolation after transport to the central grid.
We defer the proof to Section~\ref{sec:analysis}.

\subsection{Scales and conditioning}
In the proof of Theorem~\ref{thm:cm}, $K=nk$ is fixed before the level
varies. Put $\beta=d^K$ and take $M=m^K$, where $m\to\infty$ and $M$
is prime to the fixed excluded primes. Here $m$ is the auxiliary index,
independent of the length of the list in Theorem~A. All logarithms
in estimates are binary. Set
\begin{equation}\label{eq:scales}
 \begin{gathered}
 a_0=(100\beta K)^{-1},\qquad
 U=\lceil(\log m)^{10K}\rceil,\qquad R=2^{(\log\log m)^2},\\
 D_0>1,\qquad \log R=o(\log D_0),\qquad \log D_0=o(\log m),\\
 P=mD_0^{2a_0},\qquad t_{\rm pow}=U^{100}.
 \end{gathered}
\end{equation}
Thus $U^c=o(R)$, $R^c=o(D_0)$, $mR^c=o(P)$ and $PR^c=m^{1+o(1)}$
for every fixed $c>0$.

For a nonzero rational space $W\subset\cL_\Q$, let $B(W)$ be the
smallest possible maximum sup norm of a basis of $W\cap\cL$. Write
$W_M$ for reduction of that lattice. For $S\subset\cL/M\cL$ a subgroup
of index $m$ put
\[
 d_W(S)=[\cL/M\cL:S+W_M].
\]
Use the same definitions on the central lattice when the labels have
been transported.
\begin{definition}\label{def:cond}
The pair $(S,\hI)$ is \emph{conditioned} if the columns
\begin{equation}\label{eq:cond}
 \left(\exp(\tau f(\lambda)/M)\exp(u f(\hI))\bmod u^m
          \right)_{\lambda\in S},
 \qquad f\in[0,M)^\beta\cap\Z^\beta ,
\end{equation}
form a basis of $\bigoplus_{\lambda\in S}\C[u]/(u^m)$, with the
logarithms of the norms of the matrix and its inverse both
$O(m\log m)$ in the monomial basis. The rows $f$ are integral
linear forms in the chosen tensor basis.
\end{definition}
There are $M^\beta$ columns and $m|S|=M^\beta$ rows.

\begin{lemma}[Interpolation on division grids]\label{lem:grids}
For the division grids and comparisons of Section~\ref{sec:extract},
the following assertions hold along every unbounded sequence of
conditioned pairs at the scales \eqref{eq:scales}.
\begin{enumerate}
\item\label{it:complex}\textup{(Complex embeddings)}
Suppose $0\ne W=W(m)\subset\cL_\Q$ is common to the original
embeddings at a level, $B(W)=D_0^{o(1)}$ and
$\dist(\hI,W_\C)\le2^{-m^4}$. For all sufficiently large levels,
fewer than $D_0^{-a_0}[L_M:\Q]$ embeddings distinct from the
distinguished one and agreeing with it on $L_0$ satisfy
\begin{equation}\label{eq:conj}
       d_W(g_\sigma^{\otimes K}S)\ge D_0 .
\end{equation}
Here $g_\sigma$ is the action on the original division labels.
\item\label{it:finite}\textup{(Interpolation at finite places)}
There is no fixed polynomial tensor $H_D(\Gamma,s)$ over $L_0$ in the
original de Rham tensor coordinates with both properties below.
At the true parameters $(\Gamma_*,s_*)$ in the completion at $v_0$,
it equals $e_*\kt$. At each invertible integral sample $(j,s)$ of
polynomial size and every $v\mid v_0$ and $\sigma$, the tensor
\begin{equation}\label{eq:sample}
 (D_\sigma \sigma(K_j))\kt\,\sigma(H_D(j,s))
\end{equation}
lies in the complexification of a nonzero rational space $W'$ on the
central lattice from a fixed finite list, with
\[
       d_{W'}(A_{v,\sigma}^{\otimes K}S)\ge D_0.
\]
Here $K_j$ denotes the specialization of $K_\Gamma$, and invertibility
is required of every block. The extra scalar $s$ may be omitted.
\end{enumerate}
\end{lemma}

The finite list and the tensor in part~\textup{(2)} may depend on
$K$. We may enlarge $L_0$ once to contain the required algebraic
data. The index bound concerns only the spaces and changes of
labels that occur at the samples. This is precisely where we use
the compression criterion of \cite[Proposition 3.4]{FW}.

\section{Choosing subgroups with a prescribed projection}\label{sec:groups}

Assume for contradiction that $z<h$ in \eqref{eq:cm}. Choose $k$
so large that
\begin{equation}\label{eq:strict}
                  D_k>C_1 k^z
\end{equation}
by Proposition~\ref{prop:two}. All dimensions, varieties, denominators
and the finite list of central spaces are now fixed. The construction
below refines the choice of complements in \cite[Proposition 6.3]{FW}.

\subsection{Stopping at short relations}
Choose a large real $X$ and define
\[
 \delta=a_0/100,\qquad
 \epsilon=(\delta/4)^\beta/200,\qquad
 X_j=X^{100^{-j}},\qquad y_j=(\log X)^{\epsilon(4/\delta)^j}.
\]
Start with $W_0=\Sym^K(V)$ in invariant tensor conventions. Obtain
$W_{j+1}$ by intersecting $W_j$ with the kernels of all integral rows
$f$ satisfying
\[
       \|f\|_\infty\le 2^{y_j^2},\qquad
       |f(\hI)|<2^{-X_j^{1/10}} .
\]
For $1\le j\le\beta$ the defining equations through step $j-1$ have
coefficients at most $2^{y_{j-1}^2}$, including fixed equations for
$W_0$ for large $X$. Choose independent rows, then an invertible
square minor. Cramer's rule corrects $\hI$ to a vector in $(W_j)_\C$
with error at most
$2^{O_\beta(y_{j-1}^2)-X_{j-1}^{1/10}}$. The same minor, of determinant
$q_0\ne0$, identifies the integral kernel by free coordinates with a
sublattice of $\Z^{\dim W_j}$ containing $q_0\Z^{\dim W_j}$.
A Hermite basis and back substitution give log basis norm
$O_\beta(1+y_{j-1}^2)$. Since $y_j^\delta=y_{j-1}^4$ and
$X_{j-1}^{1/10}=X_j^{10}$, these estimates give
\[
 B(W_j)\le 2^{y_j^\delta},\qquad
 \dist(\hI,(W_j)_\C)\le2^{-X_j^5}.
\]
At $j=0$ use the symmetric orbit sums and distance zero. The tensor
$\hI$ is nonzero, so every space remains nonzero and some $j<\beta$
has $W_j=W_{j+1}$. At the first such index put $W=W_j$, $w=\dim W$,
$y=y_j$, $m_*=X_j$. We have
\begin{equation}\label{eq:short}
 \|f\|_\infty\le 2^{y^2},\quad f|_W\ne0
       \quad\Longrightarrow\quad |f(\hI)|\ge2^{-m_*^{1/10}} .
\end{equation}

\subsection{A prime chosen before the complements}
Put
\[
 \Lambda=\prod_{y\le\ell\le2y,\ \ell\ {\rm prime}}\ell,\qquad
 t_0=\lceil y^{a_0/4}\rceil,\qquad D_0=y^{t_0}.
\]
We will take a prime $q$ such that $m=q\Lambda^w\in[m_*,2m_*]$.
The choice of $\epsilon$ implies $\log\Lambda=O(y)=o(\log m_*)$,
$\log D_0=o(\log m_*)$ and $(\log\log m_*)^2=o(\log D_0)$, uniformly
in the possible stopping indices. Also $y^\delta=o(\log D_0)$.
Thus \eqref{eq:scales} holds. The estimates on $W$ give the basis
and distance requirements of Lemma~\ref{lem:grids}(1).

Let $e_0$ denote the row extracting the all-scalar coordinate, so
$e_0(\hI)=\tau^K$. For each $\ell\mid\Lambda$ choose any complement
$C_\ell$ to $W_\ell$ in $\cL/\ell\cL$. Impose
\begin{equation}\label{eq:S}
 S=\{s\in\cL/M\cL\mid s\bmod\ell\in C_\ell\ 
  (\ell\mid\Lambda),\quad e_0(s)=0\bmod q\}.
\end{equation}
The index is $q\Lambda^w=m$ by the Chinese remainder theorem.

\begin{lemma}\label{lem:uniform}
One can choose $q$ so that \eqref{eq:S} is conditioned for every
choice of the complements.
\end{lemma}
\begin{proof}
Fourier transformation on $S$ separates the columns of
\eqref{eq:cond} by the restriction of their characters. Each block is
a Vandermonde matrix with $m$ nodes $f(\hI)$, with row factorials
and Fourier normalization. Two different rows of frequencies in a
block have difference
\[
 f-f'=\frac{M}{\Lambda}
       \left(\frac{j'}q e_0+f_0\right),\qquad
 |j'|<q\Lambda,\qquad (f_0)_0=0,\qquad
 f_0\in\Z^\beta,\quad \|f_0\|_\infty<\Lambda .
\]
Indeed the lifts of $S$ contain $\Lambda$ times every other basis
vector and $q\Lambda$ times the first one. For fixed $f_0$ at most
one eligible prime can admit a nonintegral $j'/q$ with
\[
  |j'/q+f_0(\hI)/\tau^K|<2^{-m_*^{1/5}},
\]
by separation of fractions with distinct prime denominators. There
are $m_*^{o(1)}$ choices of $f_0$ and $m_*^{1-o(1)}$ eligible primes by
the prime number theorem. Exclude these bad primes. For integral $j'/q$,
a violation would imply by \eqref{eq:short} that the integral row
$(j'/q)e_0+f_0$ vanishes on $W$. It also vanishes on $C_\ell$ modulo
each $\ell\mid\Lambda$, since the characters agree on $S$. Thus every
entry is divisible by $\Lambda$, contradicting its size and nonvanishing.

For fixed $f,f_0$, successive $j'$ give node differences separated by
$|\tau|^K M/(q\Lambda)$. At most $m_*^{o(1)}$ nodes are within $m^{-3}$
of one node. The sum of positive logarithms of reciprocal distances
is at most $O(m\log m)+m_*^{1/5+o(1)}$. All nodes are polynomially
bounded. Lagrange interpolation now bounds the inverse log norm by
$O(m\log m)$, including the factorials. The forward bound follows
directly from the entries. The exclusions were independent of the
complements.
\end{proof}

\subsection{Residual movement}
After a fixed finite extension the Galois action on the normalized
abelian columns is the same in every slot and is contained in $T$.
For large $\ell$ its reduction detects polynomial identities on $T$
of any fixed bounded degree. Here is the precise reason in the CM
case. The CM Mumford--Tate theorem \cite{Yu} and the integral index bound
\cite[Theorem A(i)]{CaM} give bounded index in $T(\Z_\ell)$ away from
finitely many primes, in a smooth integral model. Reduction surjects
onto $T(\F_\ell)$ and this last group has cardinality
$\asymp\ell^{\dim T}$. A proper bounded-degree hypersurface section
of the geometrically irreducible torus has $O(\ell^{\dim T-1})$
rational points by the degree bound for affine varieties over finite
fields. This also works for equations whose coefficients vary with
$\ell$. It gives the bounded-degree assertion used in
\cite[Lemma 16.1(1)]{FW}.

\begin{lemma}\label{lem:move}
If $\rank J_k(W)<D_k$, then $W_\ell$ is moved by some Galois element
at every prime of $[y,2y]$ outside $O_K(1+y^\delta)$ exceptions.
If $\rank J_k(W)\ge D_k$, the same lower bound on the rank survives
reduction outside at most that many exceptions.
\end{lemma}
\begin{proof}
The polynomial \eqref{eq:J} makes $J_k$ equivariant under $T$ on
the whole tensor space for the output action already described.
For a connected torus in characteristic zero the span of the orbit
of a vector equals the span generated by words in the differentiated
action, including the identity. Indeed the latter is Lie stable, hence
group stable by connectedness, and the reverse inclusion follows by
differentiating the orbit span. Choose $D_k$ words in a rational Lie
algebra basis giving independent values at $J_k(\hI)$. The independence
holds in a fixed neighborhood. Apply these words after $J_k$ to the
short integral basis of $W$. Since $W_\C$ contains a tensor in that
neighborhood of $\hI$, the resulting columns have a nonzero minor of
order $D_k$. Clearing fixed denominators gives an integer of log size
$O_K(1+y^\delta)$.

Discard its prime divisors and the fixed exceptional primes. If $W_\ell$
were Galois stable, its projected image would be stable under the
residual action. Stability is expressed by bounded-degree equations
using a basis and annihilating rows of the image. Hence the whole torus
and then its Lie algebra would preserve the image. The surviving minor
would force its dimension to be at least $D_k$, impossible if its
characteristic-zero rank was smaller. In the other case use just one
nonzero minor of $J_k$ on the same basis.
\end{proof}

\begin{prop}\label{prop:subgroups}
If $z<h$ and $k$ satisfies \eqref{eq:strict}, there are arbitrarily
large conditioned levels with
\begin{equation}\label{eq:indices}
 d_{W_\sigma}(A_{v,\sigma}^{\otimes K} S)\ge D_0
 \qquad\text{for every $v\mid v_0$ and every $\sigma$.}
\end{equation}
\end{prop}
\begin{proof}
Suppose $\rank J_k(W)<D_k$ at arbitrarily large stops. At each
nonexceptional prime of Lemma~\ref{lem:move}, at least half of
$\Gal(L_M/L_0)$ moves $W_\ell$ since its stabilizer is proper. The
field contains the relevant full torsion. Averaging shows that a fixed
positive fraction of elements move the space at a quarter or more of
the primes in the interval for large $y$. No independence of division
fields is required.

For such an element $g$ (acting on the tensor power), choose complements
independently and uniformly. At a moved prime the probability that
$gC_\ell\cap W_\ell\ne0$ is at least $1/\ell$. In fact project along
the random complement $gC_\ell$ onto $gW_\ell$. Modulo
$I_\ell=W_\ell\cap gW_\ell$ the restriction to $W_\ell$ is a uniform
linear map $W_\ell/I_\ell\to gW_\ell/I_\ell$ between spaces of the
same positive dimension. This follows by writing complements as graphs
of arbitrary maps from one fixed complement. A square matrix is singular
with probability $1-\prod_{j=1}^{\dim(W_\ell/I_\ell)}(1-\ell^{-j})
\ge1/\ell$. Correct a kernel vector by an element of $I_\ell$ to get
an actual intersection. Each success forces $\ell\mid d_W(gS)$.

Partition the moved primes as evenly as possible into $t_0$ groups.
Each group contains $\gg y/(t_0\log y)$ primes. For a group of
$r$ primes the probability of at least one success is at least
$1-(1-1/(2y))^r$. By independence across the groups, the probability
of a success in every group is at least
\[
   \left(\frac{c}{t_0\log y}\right)^{t_0}\ge D_0^{-a_0/2}
\]
for some $c>0$ and all large $y$. Each such outcome gives index
at least $y^{t_0}=D_0$.
Averaging over the complements gives a choice for which
$\gg D_0^{-a_0/2}[L_M:L_0]$ embeddings satisfy \eqref{eq:conj}.
These embeddings exclude the distinguished one, which moves no
space. Since $[L_0:\Q]$ is fixed, the count exceeds
$D_0^{-a_0}[L_M:\Q]$ for large $y$. Lemma~\ref{lem:uniform} ensures
conditioning for this choice, so the count contradicts
Lemma~\ref{lem:grids}(1). Thus $\rank J_k(W)\ge D_k$ at all
sufficiently large stops.

We now prescribe the complements. Outside the exceptional primes
choose $C_\ell$ so that $J_k(C_\ell)$ complements $J_k(W_\ell)$ in
$\im J_k$. First complement $W_\ell\cap\ker J_k$ inside the kernel,
then adjoin lifts of a basis of a complement in the image. At the other
primes choose any complement. The quotient by $C_\ell$ surjects onto
$\im J_k/J_k(C_\ell)$, of dimension at least $D_k$. By
\eqref{eq:two} and \eqref{eq:strict}, the pullback of $(W_\sigma)_\ell$
cannot fill it for any actual relabeling. Thus each good prime divides
the index in \eqref{eq:indices}, simultaneously for every $v,\sigma$.
The logarithm of their product is $\gg y$, exceeding $\log D_0$.
Conditioning persists by Lemma~\ref{lem:uniform}.
\end{proof}

\section{The polynomial interpolation argument}\label{sec:finish}

\begin{proof}[Proof of Theorem~\ref{thm:cm}]
Suppose $z<h$ and use the conditioned levels of
Proposition~\ref{prop:subgroups}. Set $\Delta_\Gamma=\prod_t\det K_t$.
The entries of $\Delta_\Gamma K_\Gamma^{-1}$ are polynomials, by
the adjugate formula on each block, including the scalar block.
Use the projector of \eqref{eq:WD} and introduce one scalar variable
$s$. Form the fixed polynomial tensor
\begin{equation}\label{eq:projector}
       H_D(\Gamma,s)=s(\Delta_\Gamma K_\Gamma^{-1})\kt
                       P_D\bigl((K_\Gamma e_*)\kt\bigr).
\end{equation}
Its coefficients are algebraic. Enlarge $L_0$ to contain them before
choosing the levels. The comparison parameters lie in a fixed local
field as explained in Section~\ref{sec:transport}. Since $P_D$ fixes
$(K_*e_*)\kt$, at $s_*=\Delta_{\Gamma_*}^{-K}$ one has
$H_D(\Gamma_*,s_*)=e_*\kt$.

At an invertible integral sample the tensor in \eqref{eq:sample}
becomes
\[
 s\Delta_j^K D_\sigma\kt\,\sigma\left(P_D((K_j e_*)\kt)\right).
\]
The inverse matrices in \eqref{eq:projector} have cancelled before the
projector is evaluated in Betti coordinates. By \eqref{eq:contain}
the result belongs to $(W_\sigma)_\C$. Each $W_\sigma$ is nonzero,
since the true tensor has first coordinate one. These are a fixed
finite list and \eqref{eq:indices} supplies their indices. This
contradicts Lemma~\ref{lem:grids}(2), proving $z\ge h$.
\end{proof}

This also explains why estimating the dimension of the entire central
space would be wasteful. Only its image under $J_k$ after each actual
change of labels matters. The other entries of the linear map $R$ in
\eqref{eq:WD} may have arbitrarily many independent parameters.

\section{Proof of the interpolation lemma}\label{sec:analysis}

We prove Lemma~\ref{lem:grids} in two steps. For part~(1) we work
on the original grid and count complex places. For part~(2) we
transport the shifts to the central grid, interpolate there and
apply the trace estimate at places above $v_0$. Both arguments use
the same tensor $T_m$.

\subsection{Estimates of Fan and Wan}\label{sec:estimates}
We recall the estimates of \cite[\S\S3--5, 19 and Appendix A]{FW}
in the forms used below. We explain how to handle several lifts
without an ordinary splitting and how to check the index condition
for the prescribed list of spaces.

Let $J_0=\lceil mR^{40}\rceil$. A jet at a grid point is the truncated
polynomial in $d$ tangent variables $\xi$ of total degree $<J_0$,
in the monomial basis. The full space is their direct sum over the
$M^d$ labels. A rank fraction means rank divided by the dimension
of this space, or of the total state space for products of operators.
For a number field $L$ the joint logarithmic size of an array bounds
both the largest archimedean $\log^+$ of any entry and
$[L:\Q]^{-1}\log \mathrm N(\mathfrak a)$, where $\mathfrak a$ is a
common integral denominator ideal. We impose local log bounds above
$v_0$ separately. A joint bound for a polynomial includes all its
coefficients.

For an invertible comparison matrix $C$, a character jet is
\[
      \exp\bigl(\tau r(\theta+C^{-1}\xi)\bigr)\bmod(\xi)^{J_0},
      \qquad \theta\in M^{-1}\Z^d/\Z^d .
\]
A shift is multiplication by such a jet with $\|r\|_\infty\le m$.
The full character basis uses $r=q+Mi$, with $q\in[0,M)^d\cap\Z^d$,
$i\in\Z_{\ge0}^d$ and $|i|_1<J_0$. Fourier transformation followed by
the triangular change in variables $\exp((\tau MC^{-1}\xi)_a)-1$
gives this basis. We use the following results in the indicated forms.

\smallskip
\noindent\emph{Approximation and localization.}
The pure abelian factors of \cite[Lemmas 4.1, 4.2 and 19.4]{FW}
give algebraic approximations to the character jets at the distinguished
embedding. For arbitrarily large fixed $A_*,T_*$ the allowed norm
error is $2^{-mR^{T_*}}$ and the exceptional rank fraction is
$O(R^{-A_*})$. The approximating polynomials have degree and joint log
coefficient size $mR^{O(1)}$. For localization at a sample, consider
a holomorphic function of the label coordinates on a tube of radius
$cR^{-b_1}$ about the good part of the real cube, of log norm
$PR^{O(1)}$. Here $b_1$ is fixed, and the omitted set enlarged by
four tube widths, including the boundary strip, has sufficiently small
inverse-power grid fraction. Its jets with increment $C^{-1}\xi$,
where $\|C\|+\|C^{-1}\|\le m^{O(1)}$, can be changed in norm by
$2^{-PR^{c'}}$ for any fixed $c'>0$ to operators block diagonal in
common frequency boxes of side $PR^{O(1)}$, up to arbitrarily small
fixed inverse powers of $R$ in rank fraction. The log norms of the
two parts in that basis are $PR^{O(1)}$. The boxes may depend on
precision and are common on a given jet space.

\smallskip
\noindent\emph{Correction and lifting.}
For $Q=m$ or $P$, the estimates in \cite[Lemmas 19.2--19.3]{FW}
apply a common right multiplier $C'$ to jet arrays with entries
polynomial in fixed chart generators, of degree and joint log coefficient
size $QR^{O(1)}$, with the same local bound. Prescribed rows may be
zeroed. The fraction of rank of $I-C'$ is $O(R^{-A_*})$, and after
correction the evaluated coefficient arrays have joint and local log
size $QR^{O(1)}$. For any parameters the correction is performed
on all coefficients together. We also use the local lifting estimate
\cite[Lemma 5.5]{FW}. A matrix of rank $r$ and local log size $H_0$
over $L_v$ for $v\mid p$ can be approximated to $2^{-B_0}$ entrywise
by a matrix over $L$ of rank at most $r$ and joint size
\[
 O_p\bigl(H_0+B_0+\log(2+r)+\log([L:\Q]\operatorname{rd}(L))\bigr).
\]
Here $\operatorname{rd}$ denotes root discriminant. The rank control
comes from lifting a factorization through a maximal minor.

\smallskip
\noindent\emph{Construction, compression and trace.}
We recall the interface of \cite[Propositions 3.3 and 3.4]{FW} to
specify what the shift estimates must accomplish. A chain with $n_0$
binary choices gives the slices of a tensor by matrix products
$A_{\rm out} A_{n_0,z_{n_0}}\cdots A_{1,z_1} A_{\rm in}$. The target
has entries
\[
 (T_{\rm id})_{z,(y',i'),(y,i)}
   =\mathbf1_{y'=z=y}\mathbf1_{i'=i},
\]
where $y,y',z$ are words of $n_0$ bits, $1\le i,i'\le d_0$,
$d_0\ge2$ and $n_0+\log d_0\le U/2$. A compressed model has a state
indexed by three sets of sizes $A_0,I_0,H_0$. Each station acts, for
each choice, as
$e_a\otimes e_i\otimes v\mapsto e_a\otimes e_i\otimes L(a)v$
up to an operator of rank fraction $o(U^{-c})$ for every fixed $c$.
The components and arbitrary endpoint maps have log norms $m^{O(1)}$.
The dimension conditions are
\[
 \log(A_0I_0H_0)\le n_0+\log d_0+o(U^{-c})\quad(c>0),\qquad
 \frac{n_0-\log A_0-2\log H_0}{\log U}\longrightarrow+\infty .
\]

Given \eqref{eq:cond} and the distinguished shift estimates, the
construction produces a tensor $T_m$ of joint log size $mR^{O(1)}$
with relative Frobenius error at most $2^{-U^{400}}$ from $T_{\rm id}$
at the distinguished embedding. The coupling uses $K$ groups of
$L_1=\lceil(\log m)^3\rceil$ jets. In a full selection, one jet is
chosen from each group, with one copy of \eqref{eq:cond}. Proper
selections have independent variables of combined degree
$<J'=\lceil mR^{20}\rceil$. In a full selection the differential
exponential contracts one derivative in each jet against $uH_D$,
where $H_D$ is the chosen tensor of de Rham coordinates. Its finite
Fourier factor uses the product of the selected frequencies on the
selection label. Proper selections use their independent variables.
These truncated operations are algebraic. Their truncation orders
are bounded by $J'+L_1^K m$ for differentiation and a common factorial
bounds the resulting denominators. For a comparison $C$ the tensor
in \eqref{eq:cond} is then $(\tau C^{-1})\kt H_D$.

The compression assertion applies to a relabeled chain with these
couplings and localized shifts if there is a rational space $W$ with
\begin{equation}\label{eq:compress}
 0<\dim W\le\beta,\quad B(W)=D_0^{o(1)},\quad
 \dist((\tau C^{-1})\kt H_D,W_\C)\le2^{-m^4},\quad d_W(S')\ge D_0
\end{equation}
for the relabeled subgroup $S'$. The shift, coefficient, correction
and endpoint log norms in the original bases are at most $PR^{O(1)}$.
The resulting models have absolute Frobenius error $2^{-PR^{c'}}$
at any fixed required exponent $c'>0$. The bounds for the full
operators are independent of this last exponent.

The trace estimate forbids either of the following for this $T_m$ over
totally imaginary fields of polynomial degree and root discriminant.
First, compressed models to absolute error $2^{-P}$ cannot occur at
other complex places of total weight at least $D_0^{-a_0}$. Second,
at places $v\mid p$ of at least that total weight there cannot be
entrywise approximations
\begin{equation}\label{eq:forbidden}
 \left\|T_m^{\otimes t_{\rm pow}}-
   \sum_j c_{vj}T_{vj}^{\otimes t_{\rm pow}}\right\|_v\le2^{-P}
\end{equation}
with at most $2^{O(U)}$ terms, arbitrary local scalars $c_{vj}$, and
algebraic samples over the same field of joint log size $PR^{O(1)}$
admitting the preceding compressed models at all complex embeddings.
Weights are local degrees divided by the field degree. This is the
point at which we use the arithmetic tensor theorem of
\cite[\S3 and Appendix A]{FW}, with the tensor power and precision
specified above.

\subsection{The original shifts}
The fields $L_M/L_0$ are Galois of degree $M^{O(1)}$ by their torsion
representations. They are unramified outside a fixed set and primes
dividing $M$ by good reduction away from finitely many places.
The different bound of \cite[Lemma 5.1]{FW} gives root discriminant
$M^{O(1)}$. In particular the fields meet the trace requirements.

For each pair $A,A_t$ choose a full symplectic level of order at least
three prime to $p$, matched on the polarized special fibre. Work in a
smooth fine Siegel moduli chart at the common point. After a fixed
extension both lifts are sections in the same residue disk. Choose
relative affine opens on the universal abelian scheme by nonvanishing
of sections of sufficiently ample line bundles, meeting the generic
point of the special fibre. The vector torsor trivializes on an affine
open. Choose fixed generators, including its vector coordinates.
Additional fixed denominators for the complex approximation can be
cleared after scaling sections to have nonzero reduction and lifting
them on the relative chart as in \cite[\S19.2]{FW}. The poles in each
factor are contained in a fixed divisor proper on the special fibre.

Here each abelian factor is unmarked, meaning that the points are
torsion with no added translate. To see how the cited approximation
applies, pull a character back to the Lie algebra. It is the exponential
of a linear form of norm $O(m)$, invariant under periods. Removing
the exponential in the vector coordinates leaves a holomorphic
function on the affine base. In fixed trivializations the changes of
vector coordinates have fixed pole order, giving the bound
$O(m\eta^{-c})$ for the logarithm of the absolute value away from an
$\eta$-neighborhood of the polar divisor, as in \cite[(19.2)]{FW}.
The positive line bundle approximation of \cite[(19.3)]{FW} and
Cauchy estimates supply the polynomial approximation with jets.
The scalar coordinate uses ordinary truncation of the exponential.
On a fixed product we multiply the approximants, taking the accuracy
in each factor large enough to absorb the log norms of the other
factors on the good sets. The exceptional fractions add. Holomorphic
tube estimates and the mesh bounds apply separately to every factor.

For the correction estimate the following uniformity is useful.
A subvariety of dimension $a$ in an abelian variety meets a translate
of the $M$-torsion in $O(M^{2a})$ points. Intersect with the pullbacks
under $[M]$ of $a$ general hyperplanes through the image point in a
symmetric very ample embedding. The base locus is finite and $[M]^*$
multiplies the numerical divisor class by $M^2$. Hence a divisor in
dimension $g$ costs fraction $O(M^{-2})$. For $g+1$ independent
translations, the tuples whose translated divisors meet have incidence
dimension at most $g+(g+1)(g-1)<g(g+1)$. Their fraction is again
$O(M^{-2})$. At fixed $j_0$ all abelian projections are uniform. Thus
the exceptional-set argument and simultaneous partition of
\cite[Lemmas 19.2--19.3]{FW} work on the fixed product, with the union
bound over factors and with polynomially many rows and places. The
vector coordinate estimates there use $[M]T=0$ here. Applying the
common right correction gives shifts $L_r$ of joint and local log
size $mR^{O(1)}$ with the claimed distinguished errors. In taking jets
each invariant derivation increases the degree by a bounded amount
and $J_0!$ clears all divided derivatives.

\begin{proof}[Proof of Lemma~\ref{lem:grids}\textup{(1)}]
Fix a sequence of conditioned pairs and spaces $W$ as in part~(1).
At embeddings fixing $L_0$ the character polynomials are unchanged,
the torsion labels being permuted by $g_\sigma$. If the roots of
unity are acted on by $\kappa$, the finite Fourier coupling changes a
selection label of length $a$ by $\kappa^{1-a}g_\sigma^{\otimes a}$,
as follows by acting on the product of the $a$ frequencies. The unit
preserves the subgroup. For a full selection the new subgroup is
therefore $g_\sigma^{\otimes K} S$. The shifts are localized for
$C_\infty$ and $H_D=e_*\kt$ gives $\hI$. If \eqref{eq:conj} holds,
\eqref{eq:compress} applies. Since $\sqrt{-1}\in L_0$, distinct
embeddings fixing its distinguished value give distinct complex
places. If at least $D_0^{-a_0}[L_M:\Q]$ such embeddings other
than the distinguished one satisfied \eqref{eq:conj}, the resulting
compressed models would occur at other complex places of total
weight at least $D_0^{-a_0}$. The first trace estimate of
Section~\ref{sec:estimates} rules this out for all sufficiently large
levels.
\end{proof}

\subsection{Taylor transport on a residue disk}\label{sec:transport}
We need the transport bounds used in \cite[\S19.3]{FW} without a
Serre--Tate frame. For each pair of lifts write $s_0$ for the central
section and $s_1$ for the other one. In \'etale coordinates $u_i$ on
the moduli chart choose paths
\[
 u_i(s_0)+u b_i,\qquad
 b_i=\frac{u_i(s_1)-u_i(s_0)}{u_*}.
\]
Choose a common nonzero algebraic $u_*$ of positive valuation no larger
than any finite valuation of the coordinate differences. Then all
$b_i$ are integral. Formal \'etaleness lifts these paths on the
residue disk and gives the designated endpoints. A coincident pair
can use the constant path.

\begin{lemma}\label{lem:transport}
On homology the horizontal matrix $L_t(u)$ from the centre is defined
and invertible on $|u|_p<1$. Both $L_t$ and $L_t^{-1}$ are bounded on
$|u|_p\le\rho$ for every fixed $|u_*|_p<\rho<1$. The comparison on the
$t$-th slot is $K_{t,*}=L_t(u_*)^{-1}$ in the endpoint frames.
\end{lemma}
\begin{proof}
On a smooth formal chart, relative first crystalline cohomology of the
smooth proper abelian scheme is a convergent isocrystal. Its realization
is relative de Rham cohomology with the Gauss--Manin connection and is
compatible with evaluation at a lift of the special point
\cite[Propositions 3.1--3.2]{Lazda}. One may work on an unramified
smooth chart with a local Frobenius lift first. The convergent Taylor
isomorphism between the two projections on the tube of the diagonal
pulls back along the constant section and our path. It gives the
horizontal isomorphism on the open unit disk, and interchanging the
projections gives the inverse. Dualize to homology. In an integral
frame on the chart both matrices have finite Gauss norm on every
strictly smaller closed disk. The endpoint comparison is evaluation
of this same isocrystal on two lifts of the common special point, also
after extension of the coefficient field. In an algebraic frame the
connection equation recursively determines the Taylor coefficients
over a fixed finite extension of $\Qp$. Evaluation at $u_*$ stays
in such a field, which can be included in the completion used above.
\end{proof}

On the universal vector extensions the horizontal lift of the base
derivation in characteristic zero is algebraic, respects addition
and induces the Gauss--Manin connection on the Lie algebra
\cite[Theorem 3.4, Proposition 3.5 and Theorem 3.9]{FM}. Use one
derivation $\partial$ on the product, lifting the common path
derivative and fixing $x$. Write $L(u)$ for the direct sum of the
$L_t(u)$ on the columns, with scalar entry one. The lifted torsion
sections $T(u)$ are horizontal. Indeed their vertical derivative
relative to the connection is killed by $[M]$, invertible on the Lie
algebra. If a projection meets a pole divisor in the special fibre,
omit that row at the receiving place. The omitted fraction is
$O(M^{-2})$ by the intersection estimate above. Retained torsion
coordinates are integral power series in $u$ because prime-to-$p$
torsion lifts uniquely and chart denominators are units at reduction.

\subsection{A single truncation before taking jets}
Let $f$ be an original approximating polynomial. Lift its expression
to the relative chart generators with coefficients held constant and
write the lift as $\widetilde f$. Define a polynomial on the centre by
\begin{equation}\label{eq:psi}
 \Psi=\sum_{j=0}^{A_1}\frac{u_*^j}{j!}
                 (\partial^j\widetilde f)|_{s_0},\qquad
 A_1=\lceil c_2 P\rceil .
\end{equation}
All factors are differentiated together. Let $\cJ_{T,J_0}f(w)$
mean the jet of $f$ obtained by adding the formal exponential of $w$
to $T$ and retaining total degree $<J_0$. Compatibility of the
connection with addition and with the formal Lie exponential gives
\begin{equation}\label{eq:jets}
 \sum_{j\ge0}\frac{u^j}{j!}
    \cJ_{T(0),J_0}\bigl((\partial^j\widetilde f)|_{s_0}\bigr)(w)
 =\cJ_{T(u),J_0}\widetilde f(L(u)w).
\end{equation}
Indeed the derivatives of the right side along a horizontal section
are the evaluations of the iterated horizontal derivatives. At $u=0$
this identifies every Taylor coefficient, as in \cite[(19.4)]{FW}.

Let $D_f=mR^{O(1)}$ bound the degrees and coefficient log sizes,
including at the receiving places. On $|u|_p\le\rho$ the coefficients
in $w$ of the right side have Gauss norm at most
$p^{O_\rho(D_f+J_0+1)}$. The retained generators are bounded and each
of the finitely many invariant derivations has a fixed polynomial
presentation. The divided factorials cost at most $p^{J_0/(p-1)}$
by Legendre's formula. Lemma~\ref{lem:transport} bounds $L(u)$, and
substitution $w=K_*\xi$ costs a fixed exponential in $J_0$.
The tail of \eqref{eq:jets} at $u_*$ is consequently bounded by
\begin{equation}\label{eq:tail}
 p^{O_\rho(D_f+J_0+1)}
       \left(\frac{|u_*|_p}{\rho}\right)^{A_1+1}\le 2^{-40P}
\end{equation}
for sufficiently large fixed $c_2$, since $D_f+J_0=o(P)$. This
argument includes $p=2$ and places no restriction on Newton slopes.

On the retained rows at $v$ let $D_v(\Gamma)$ be multiplication by
the jets of $\Psi$ at the central torsion points with increment
$K_\Gamma\xi$, reordered into the original labels. Write $D_{v,*}$
for the uncorrected original jets restricted to the same rows. Set
both arrays to zero elsewhere. Since $L(u_*)K_*=I$,
\eqref{eq:tail} bounds $D_v(\Gamma_*)-D_{v,*}$ entrywise.

\subsection{Sizes and a constant correction}
After localizing the relative affine presentation once, each
application of $\partial$ adds bounded degree and a fixed denominator
and multiplies the coefficient sum by at most a fixed multiple of
one plus the current degree. The invariant derivatives for the final
jet obey the same rule. For $L'=A_1+D_f+J_0+1$ the degrees are
$O(L')$ and the log sizes and log common denominators before torsion
evaluation are bounded by
\[
       O(L'\log(2+L'+M))=PR^{O(1)} .
\]
Here $A_1!J_0!$ clears the divided powers and $M^{O(L')}$ accounts
for the scalar grid. Fixed changes of algebraic frame cost $O(L')$
in log size. The final substitution adds degree at most $J_0$ in a
fixed number of parameters.

Apply the common right correction on the central grid simultaneously
to all coefficients, returning it to the original ordering as $C_v$.
The array $D_v(\Gamma)C_v$ has joint log coefficient size $PR^{O(1)}$,
and $I-C_v$ has rank fraction $O(R^{-A_*})$. For the shift $L_r$
corresponding to $f$ form the single local correction
\[
 E_v=(L_r-D_{v,*})+D_v(\Gamma_*)(I-C_v).
\]
The first term has small rank by the original correction and the
deleted rows. The second has rank bounded by that of $I-C_v$.
The local log norm is $PR^{O(1)}$ by the retained chart bound,
\eqref{eq:tail} and the corrected coefficient bound at the fixed
parameters. Lift $E_v$ over $L_M$ to $\widehat E_v$ with no larger
rank and entrywise error at most $2^{-40P}$ by \cite[Lemma 5.5]{FW}.
A common power of $p$ clears the local factors in this construction
at all receiving places. Set
\begin{equation}\label{eq:shifts}
 L_{r,v}(\Gamma)=D_v(\Gamma)C_v+\widehat E_v .
\end{equation}
The identity
\[
 L_{r,v}(\Gamma_*)-L_r
    =D_v(\Gamma_*)-D_{v,*}+\widehat E_v-E_v
\]
gives error at most $2^{-30P}$. In particular this estimate never
multiplies the small truncation error by a right correction of
unknown local norm.

At an integral sample $j$ with invertible blocks of polynomial size
the complex functions are the conjugates of $\Psi$ in the central
charts. Their increments for localization are
\begin{equation}\label{eq:increment}
       C_{\sigma,j}^{-1}\xi=\tau^{-1}D_\sigma\sigma(K_j)\xi .
\end{equation}
The additive entry is one. Each abelian entry uses the inverse central
period matrix followed by the sampled change of tangent coordinates.
Both $C_{\sigma,j}$ and its inverse have polynomial norms by the
adjugate formula in fixed dimension. The fixed pole orders of the
generators and the degree and size estimates give log bounds $PR^{O(1)}$
on the complex tubes away from the divisors. The localization estimate
therefore applies to the full analytic array outside these tubes,
including rows previously omitted at $v$.

On the common good rows the change to the corrected array factors
through $C_v-I$, apart from $\widehat E_v$. The other rows contribute
at most their number times the jet dimension to the rank. Subtracting
the two bounded arrays gives the log norm bound on the difference.
Thus the extra rank fraction can be made $O(R^{-A_*})$ and the
log norm is $PR^{O(1)}$. This comparison requires no assumption on
where the $v$-omitted rows land in the complex grid. The relabeling
is precisely $A_{v,\sigma}$ and is independent of $r$ and $j$.

\subsection{Interpolation at the finite places}
\begin{proof}[Proof of Lemma~\ref{lem:grids}\textup{(2)}]
Suppose that a fixed polynomial tensor $H_D(\Gamma,s)$ and a finite
list of rational spaces satisfy both requirements of part~(2) along
an unbounded sequence of conditioned pairs.
In the construction of $T_m$ keep all Fourier factors, endpoint
operators, scalar coefficients and low-rank corrections. At a receiving
place substitute \eqref{eq:shifts} in the shifts and the polynomial
$H_D(\Gamma,s)$ in the full differential couplings. This yields a
polynomial tensor $\widetilde T_v(\Gamma,s)$. At the true parameters
the couplings agree exactly. The shifts have errors at most $2^{-30P}$
and the true operator log norms are $mR^{O(1)}$. Telescoping the
products, even after taking $t_{\rm pow}$ copies, costs $mR^{O(1)}
=o(P)$ bits by \eqref{eq:scales}. This gives an entrywise error
below $2^{-P}$ for the powered tensor.

We explain the use of the smaller list in the compression step.
At a sample, \eqref{eq:increment} identifies the transformed tensor
with \eqref{eq:sample}. Its distance to the assigned space is zero.
The finite list has bounded saturated bases and the prescribed index
is exactly the last condition of \eqref{eq:compress}. For
$w'=\dim W'$ use box length $q_0=\lfloor D_0^{1/(2w')}\rfloor$.
The boundary and padding errors per full selection in the proof of
\cite[Propositions 3.4 and 3.7]{FW} are bounded by
\[
 O\left(\frac{D_0^{2a_0K+o(1)}}{q_0}
           +\frac{q_0^{w'}}{d_{W'}(A_{v,\sigma}^{\otimes K}S)}\right)
 \le D_0^{-1/(3w')}.
\]
Indeed $2a_0K=1/(50\beta)$ and $w'\le\beta$. The number of occurrences
costs at most fixed powers of $R$ and $\log m$. The error is still
$o(U^{-c})$ for every $c>0$. Hence the same construction gives the
required compressed models at every embedding. The dimension cutoff
in \cite[Proposition 3.7]{FW} serves to guarantee the index test in
that application. Here we have verified the test for each actual
sample directly.

Finally interpolate \emph{after} taking the tensor power. Each
coordinate degree is at most $D_1=PR^{O(1)}=m^{1+o(1)}$, increasing
$D_1$ to an integer if necessary. Indeed the degrees of the shifts
have this bound, the truncated differential exponentials have order
at most $J'+L_1^K m$, and the number of factors and the tensor power
cost at most fixed powers of $R$. Use $0,\ldots,D_1$ in each scalar
and off-diagonal coordinate. Translate the diagonal ranges by
$2n(D_1+1)$, so every square block is strictly diagonally dominant.
The Cartesian set has polynomial cardinality because the number of
variables is fixed. Exact interpolation over the completion expresses
the powered tensor at the true parameters as a linear combination of
$T_{vj}^{\otimes t_{\rm pow}}$ with $T_{vj}$ the unpowered samples.
Together with the local error this is \eqref{eq:forbidden}. The
coefficients need no local size bound. The places above $v_0$ have
total weight $[(L_0)_{v_0}:\Qp]/[L_0:\Q]>0$, independent of $M$.
For large $m$ this weight exceeds $D_0^{-a_0}$, and the polynomial
number of samples is at most $2^{O(U)}$. The second trace estimate
of Section~\ref{sec:estimates} now contradicts \eqref{eq:forbidden}.
This proves part~(2) and completes the proof of the lemma.
\end{proof}

\section{Examples and exact computation}\label{sec:ex}

\subsection{The first positive rank}
Take $N=3$ and $p\equiv2\pmod3$. The column for $1/3$ is
$(-1/3,1/3)^{\mathsf t}$ and the column for $2/3$ is its negative.
Reflection gives the algebraic product. By Corollary~B, $\Ga(1/3)$
is transcendental, including when $p=2$. The geometry explains why
comparison beyond ordinary reduction is needed even here.
Cubing permutes $\F_p$, so $x^3+y^3=1$ has $p$ affine points and the
projective cubic has one point at infinity. Its Frobenius polynomial
is $X^2+p$. Both roots have valuation $1/2$, so the elliptic curve
is supersingular.

\subsection{A quadratic coefficient at denominator seven}
Let $p=2$, $N=7$ and use $A,B,C$ from the introduction. Opposite
rows of $D$ are negatives. On the first three rows,
\[
  7D_{\{1,2,3\}}=
  \begin{pmatrix}-1&-2&-3\\-2&3&1\\-3&1&-2\end{pmatrix}.
\]
The third column is the sum of the first two and the leading minor
is $-7$. The integral kernel is $\Z(1,1,-1)$. We compute the
algebraic factor explicitly.

For the inverse Teichm\"uller character on $\F_8^\times$ let $g$ be
its Gauss sum with additive character $(-1)^{\Tr_{\F_8/\F_2}}$.
The Gross--Koblitz formula with $\pi_2=-2$ gives
\[
           \Gamma_2(1/7)\Gamma_2(2/7)\Gamma_2(4/7)=g/2.
\]
The six nonidentity powers of a generator form two squaring orbits.
One has trace zero and the other trace one, since the trace kernel
has four elements and $\Tr(1)=1$. For a primitive seventh root $\zeta$
the periods $\zeta+\zeta^2+\zeta^4$ and $\zeta^3+\zeta^5+\zeta^6$
have sum $-1$ and product $2$. Thus $g=-1\pm\sqrt{-7}$.
Reflection gives $\Gamma_2(3/7)\Gamma_2(4/7)=-1$. To fix this sign,
reduce the arguments modulo eight to $5$ and $4$ and use the defining
products. The congruence in Section~\ref{sec:symbols} justifies this reduction. Consequently
\[
        AB=uC,\qquad u=-g/2,\qquad u^2-u+2=0 .
\]
The unit root is the unique odd root by Hensel's lemma. Directly,
$(A,B,C)\equiv(209,31,285)\pmod{1024}$ and $u\equiv91\pmod{1024}$.
By Theorem~A the nonzero minor gives algebraic independence of
$A$ and $B$. The full ideal of relations over $\B$ is therefore
$(X_1X_2-uX_3)$.

\subsection{A composite level}
For $p=5$ and $N=24$ we have $h_N=2$ and
$-1\notin\langle5\rangle$. Formula~\eqref{eq:r} gives $r_N=2$.
The rows $t=1,7$ on the columns $1/8,1/12$ are
\[
             \begin{pmatrix}-1/2&-1/3\\1/2&-1/3\end{pmatrix}.
\]
The determinant is $1/3$, so Theorems~A and~C show that the two
values form a transcendence basis at level $24$.
The identities $d_{1/8}=d_{3/8}$ and $d_{1/12}+2d_{11/24}=0$
on all eight rows give, by Proposition~\ref{prop:upper},
\[
    \frac{\Gamma_5(1/8)}{\Gamma_5(3/8)}\in\B^\times,\qquad
    \Gamma_5(1/12)\Gamma_5(11/24)^2\in\B^\times .
\]

\subsection{Computing the saturated lattice}
Write $a_j=Nx_j$ and let $\langle a\rangle_N$ denote the residue in
$[0,N)$. The integer matrix
\[
             (ND)_{tj}=\langle ta_j\rangle_N-\langle pta_j\rangle_N
\]
suffices. Gaussian elimination over $\Q$ selects independent columns.
For the kernel start with the columns of the identity matrix as a
basis $B_0$ of $\Z^m$. Given a current basis matrix $B'$ and a new
row $r$, skip the row if $rB'=0$. Otherwise use the extended Euclidean
algorithm to find a unimodular matrix $U'$ with
$rB'U'=(g,0,\ldots,0)$ and $g>0$. Delete the first column of $B'U'$.
The remaining columns are exactly a basis of the old lattice intersected
with $\ker r$. Induction proves the algorithm, including saturation.
A lattice basis alone need not give polynomial ideal generators without
saturation by the variables. Formula~\eqref{eq:ideal} uses all lattice
vectors.

To recover the coefficient for a specific vector, express the relation
in the rational presentation of Lemma~\ref{lem:odd}, including the orbit
sums. Clearing denominators computes a power of the desired product
from \eqref{eq:ratio}, reflection, the distribution calculation and the
Gauss sums. The remaining finitely many roots are distinguished by
successively more accurate defining products in the chosen embedding,
since distinct roots have positive $p$-adic distance.

\newpage
\subsection{Finite checks}
For reproducibility we specify the ranges and operations of small
exact checks. Loop over $p\in\{2,3,5,7,11,13\}$ and $1\le N\le32$
with $p\nmid N$. Compute the rank of the integer matrix above on
$a_j=0,\ldots,N-1$ and compare with \eqref{eq:r}. For every $i\in I$
check $c_i-c_{pi}=-d_a-d_b+d_{a+b}$ at every unit $t$, and
\eqref{eq:telescope} at $j=0$. Check \eqref{eq:split} at $k=2$ by
replacing its gamma quotient with the exact rational product
\[
 \frac{\displaystyle\prod_{\substack{1\le j\le l\\j-b'\in\Zp^\times}}
                       (j-b')}
      {\displaystyle\prod_{\substack{1\le j\le l\\p\nmid j}}j}.
\]
The rank comparisons agreed at all $152$ levels. All three index
checks agreed for the $46\,848$ admissible tuples $(p,N,r,s)$.
These checks concern the finite calculations only. The proof of
the transcendence degree lower bound uses Lemma~\ref{lem:grids}
through Theorem~\ref{thm:cm}.

\appendix
\section{A ramified elliptic comparison at three}\label{sec:ramified}

The Fermat application has $p\nmid N$. The matrix theorem also
applies when $p$ ramifies in the CM field. One example requires
discussion. For CM by $\Q(\sqrt{-3})$ at $3$, the algebraicity
assertion in \cite[Example 7.1]{AF} points to
\cite[I, \S4.6.4]{Andre}. First we check the numerical identity
used there. We then give a separate argument for the period itself.
It uses the tensor criterion of \cite[Proposition 3.7]{FW} directly,
without Theorem~\ref{thm:cm}, Lemma~\ref{lem:grids} or a unit-root
splitting.

\subsection{Two different logarithmic sums}
Use the Iwasawa logarithm $\log_3$ with $\log_3 3=0$. In this
subsection $G$ denotes Diamond's log-gamma function, with the
normalization of \cite[(8)]{Finat}. Thus for $x\notin\Z_3$ in $\Q_3$,
\[
 G(x)=\lim_{m\to\infty}3^{-m}
       \sum_{j=0}^{3^m-1}(x+j)(\log_3(x+j)-1).
\]
In the example on p.~51 of \cite{Andre} put $n=1$. The quadratic
character has values $1,-1$ at $1,2$, and $w/(2h)=3$.
The displayed Diamond sum and the subsequent expression using
Morita's function would give, respectively,
\[
       3\bigl(G(1/3)-G(2/3)\bigr)
       \quad\text{and}\quad 0
\]
for the same logarithm. These expressions are unequal.

Indeed, put $f(z)=z(\log_3 z-1)$ for $z\in\Z_3^\times$ and
$A_m(b)=3^{-m}\sum_{0\le j<3^m} f(b+3j)$ for $b=1,2$.
For $h'\in3^{m+1}\Z_3$,
\[
 f(z+h')-f(z)=h'\log_3 z+
       \sum_{k\ge2}\frac{(-1)^k(h')^k}{k(k-1)z^{k-1}}
       \ \in\ 3^{m+2}\Z_3.
\]
Here $\log_3 z\in3\Z_3$ and $v_3(k(k-1))\le k-2$ for $k\ge2$.
Group the terms of $A_{m+1}$ by $j\bmod 3^m$ to see that
$A_{m+1}(b)-A_m(b)\in3\Z_3$. Consequently
\[
  3G(b/3)=\lim_m A_m(b)\equiv-b\pmod3,\qquad
  \boxed{3\bigl(G(1/3)-G(2/3)\bigr)\equiv1\pmod3.}
\]
The character responsible for the distinction can be seen without
any convention for naming branches of $p$-adic $L$-functions.
On units write $\omega(z)\in\{1,-1\}$ for the Teichm\"uller
character and $\langle z\rangle=z/\omega(z)$. For
$\chi=1,\omega$ form the finite averages
\[
 Z_{\chi,m}(s)=\frac{1}{3^{m+1}(s-1)}
   \sum_{\substack{1\le z<3^{m+1}\\3\nmid z}}
                   \chi(z)\langle z\rangle^{1-s}.
\]
At zero, differentiation of the summand including $(s-1)^{-1}$
gives $\chi(z)\omega(z)^{-1}f(z)$. Grouping residues modulo three
and taking limits \emph{after} differentiation gives
\[
 \begin{aligned}
 \lim_m Z'_{1,m}(0)&=G(1/3)-G(2/3),\\
 \lim_m Z'_{\omega,m}(0)&=G(1/3)+G(2/3)=0 .
 \end{aligned}
\]
The last equality is Diamond's reflection formula
\cite[(10)]{Finat}. The Teichm\"uller factor is already present
in the derivative. Dropping it interchanges these two expressions.
In particular the passage from the weighted Diamond sum to the
Morita sum in \cite[I, \S4.6.4]{Andre} fails at $n=1$. This check
does not identify a normalization of a period, nor does a nonzero
logarithm imply transcendence.

\subsection{The endomorphism and its comparison matrix}
Choose $a^2=-3$ and $i=\sqrt{-1}$ positive imaginary in the
chosen complex embedding. Put $\zeta=(-1+a)/2$. Consider
\[
 B_t:\quad y^2=x^3+t x^2-x,\qquad B=B_a,\quad B'=B_{-a}.
\]
The discriminant is $16(t^2+4)$, a unit on $|t|_3<1$.
Writing $u^2=a$, the substitution $(x,y)\mapsto(ax-1,u^3y)$
identifies $B$ with $y^2=x^3+1$. Its order-three automorphism
$R_{\rm cm}:(x,y)\mapsto(\zeta x+(1-\zeta)/a,y)$ reduces to
$R_s:(x,y)\mapsto(x+1,y)$ on $B_s:y^2=x^3-x$.
The isomorphism
\[
 I:B\longrightarrow B',\qquad (x,y)\longmapsto(-x,iy)
\]
reduces to an automorphism $F$ of this common fibre satisfying
$FR_sF^{-1}=R_s^{-1}$ and $F^2=[-1]$. In particular $F^*F=1$
for Rosati adjunction. The two CM lines are exchanged. Their character ratio
is nontrivial since the Hodge cocharacter has different weights on
them. Hence the dimension on the right of \eqref{eq:cm} is one.

Write $P:H_{\dR}(B')\to H_{\dR}(B)$ for the homological comparison
by equal specialization, over the local field, and put $K=P I_*$.
Thus $K$ is the crystalline action of $F$ in de Rham homology.
It represents $R_3(F)$ up to the algebraic change of basis in
Section~\ref{sec:mt}. On the two CM lines $K$ is antidiagonal
and the product of its two off-diagonal entries is $-1$.

\begin{prop}\label{prop:ramified}
Assume the dimension criterion of \cite[Proposition 3.7]{FW}.
Then $\trdeg_{\B}\B(K_{11},K_{12},K_{21},K_{22})=1$.
\end{prop}

We compute the transport used in the proof. Use the ordered forms
$\omega_0=dx/y$, $\omega_1=x\,dx/y$, and dual coordinates on
homology. If $L(t)$ transports homology from $0$ to $t$, then
\begin{equation}\label{eq:ram-ode}
 L(0)=1,\qquad L'(t)=
 \frac1{2(t^2+4)}
 \begin{pmatrix}-t&-2\\-2&t\end{pmatrix}L(t).
\end{equation}
Indeed, on the complement of the branch points put
$Q_j=[x^jdx/y^3]$. Differentiating $x^m/y$ for $m=1,2$ gives
$Q_3=-Q_1$ and $Q_4=3Q_2-2tQ_3$. Hence
$\omega_0=tQ_2-2Q_1$ and $\omega_1=2Q_2+tQ_1$ in cohomology.
Their derivatives at fixed $x$ are $-Q_2/2,-Q_3/2$.
Restriction is injective on proper first de Rham cohomology,
giving \eqref{eq:ram-ode} in period-column coordinates.

For a column $(f,g)^{\mathsf t}$ of $L$ one obtains
\[
 (t^2+4)f''+2tf'+f/4=0,\qquad g=-(t^2+4)f'-tf/2.
\]
The first row $(A(t),C(t))$ is therefore
\[
 A(t)=\sum_{j\ge0}\frac{(-1)^j(1/4)_j^2}{(2j)!}t^{2j},\qquad
 C(t)=-\frac t4\sum_{j\ge0}
              \frac{(-1)^j(3/4)_j^2}{(2j+1)!}t^{2j},
\]
where $(x)_j$ denotes a rising factorial. For $x\in\Z_3$ the
quotient $(x)_j/j!$ is integral by continuity from integers.
Since $v_3\binom{2j}{j}=O(\log(2+j))$ by Legendre's formula,
all coefficient valuations are bounded below by $-O(\log(2+j))$.
The matrix has determinant one by \eqref{eq:ram-ode}.
It and its inverse are bounded on each strictly smaller closed
disk in $|t|_3<1$.

The family is a smooth proper lift on the chart where $t^2+4$
is invertible at $3$. The convergent direct image with constant
coefficients has the Gauss--Manin connection and is compatible
with evaluation at a common special point
\cite[\S3, Propositions 3.1--3.2]{Lazda}. Its Taylor isomorphism
from $0$ is the unique normalized solution of \eqref{eq:ram-ode}.
This identifies the computed transport with crystalline comparison
also at the two ramified arguments. Thus
\[
 P=L(a)L(-a)^{-1},\qquad
 K=L(a)\begin{pmatrix}i&0\\0&-i\end{pmatrix}L(a)^{-1}.
\]
The second equality follows by applying $I$ on the family over
$t\mapsto-t$. In particular the upper right entry in this basis
is $-2iA(a)C(a)$. The convergence calculation will also control
the transport of jets. In fact $-2iA(a)C(a)$ is the coefficient
of $(x-1/a)\,dx/y$ in the pullback of $dx/y$. These two forms
are CM eigenvectors, so it suffices to show that $K$ is not
algebraic to conclude that this particular coefficient is
transcendental.

We recall the special case of the criterion applied below.
For a fixed tensor degree and a fixed dimension threshold $b_*$,
\cite[Proposition 3.7]{FW} asks for conditioned matrices, index
at least $D$ modulo every rational subspace of smaller positive
dimension after every automorphism, polynomial degree and root
discriminant of the fields, and algebraic shifts with controlled
local substitutes. Suppose that constant substitutes approximate
the shifts to $2^{-30P_{\rm sc}}$ at the receiving places and
satisfy frequency localization at every complex embedding with
increment matrix $M_\sigma^{-1}$. Under these hypotheses the
criterion excludes a constant algebraic tensor $e^{\otimes k}$
whose transformed values
$(2\pi i M_\sigma^{-1})^{\otimes k}\sigma(e^{\otimes k})$
lie in a fixed finite list of such smaller spaces. The original
direction used for conditioning is
$(2\pi i C_\infty^{-1}e)^{\otimes k}$. We check the scales and
size requirements explicitly. In this constant case the finite-place
approximation of \cite[Proposition 3.3(2)]{FW} uses one sample
with coefficient one. The external arithmetic tensor result
enters through \cite[\S3 and Appendix A]{FW} and \cite{ATG}.
In particular, the argument below and the general proof share the
arithmetic tensor input. The argument below avoids the extension
of the dimension criterion to a prescribed list of spaces.

\begin{proof}[Proof of Proposition~\ref{prop:ramified}]
Assume that $K$ has algebraic entries. Then $P=K I_*^{-1}$
also has algebraic entries. Choose a nonzero algebraic eigenvector
$v$ for $R_{\rm cm}$ on de Rham homology. Put
\[
 e=(v,P^{-1}v)\quad\text{on }B\times B',\qquad
 (1\oplus P)e=(v,v)\quad\text{on }B\times B .
\]
On identifying $B'$ with $B$ by $I^{-1}$, the second component
of $e$ becomes $K^{-1}v$, on the opposite CM line. This difference
between the two pairs will be detected by the square tensor power.

\smallskip
\noindent\emph{Three coordinates on the original grid.}
Use integral Betti bases with $V_\Z=H_1(B(\C),\Z)\oplus
H_1(B'(\C),\Z)$, of rank four. Let $C_\infty$ be the direct
sum of the two integration matrices, mapping Betti columns to de
Rham homology. Put
\[
 w=2\pi i\,C_\infty^{-1}e,\qquad h=w^{\otimes2}.
\]
The two blocks of $w$ have nonzero coordinates $x_1,x_2$,
respectively, for which $\theta=x_2/x_1$ is nonreal and
transcendental. To see this, choose the second Betti basis by
transport under $I$. In algebraic eigenbases the comparison on $B$
has two diagonal entries $\Omega_+,\Omega_-$. They generate over
$\B$ the field of all periods and quasi-periods of the elliptic
curve, since the Weierstrass bases and the eigenbases are related
by algebraic changes on both sides. By Chudnovsky's theorem
\cite[Corollary 5]{Wald} this field has transcendence degree at
least two. Every such ratio of nonzero coordinates is an algebraic
multiple of $\Omega_+/\Omega_-$ or its inverse. For fixed nonzero $x_1$
at least one choice of $x_2$ gives a nonreal ratio, since a real
matrix of order three with primitive cube-root eigenvalues has
no real eigenline. Use the tensor coordinates $x_1^2,x_1x_2,x_2^2$
of $h$, taking one order for the mixed coordinate.

\smallskip
\noindent\emph{Conditioning and index.}
There are arbitrarily large primes $q$ for which
\begin{equation}\label{eq:ram-gap}
 |b_0+b_1\theta+b_2\theta^2|\gg q^{-1}
 \quad(0\ne b\in\Z^3,\ \|b\|_\infty<q).
\end{equation}
Indeed the real-linear map on the left before absolute values
has rank two and kernel a line containing no nonzero integral
vector. Its norm on a vector is comparable to the distance to
that line. If the minima over nonzero integral vectors in expanding cubes
are bounded away from zero the claim follows. Otherwise take
successive record minimizers $b,b'$ at strict decreases of the
minimum, with $X=\|b'\|_\infty$. They are nonparallel, as a larger
multiple along the same line cannot improve the value. Their
cross product has norm at least one and at most a constant times
$X|b_0+b_1\theta+b_2\theta^2|$, by projection onto the kernel
line. The minimum for $\|b\|_\infty<X$ is therefore $\gg X^{-1}$.
Take a prime $X/2<q<X$ for large $X$.

Use the scales of \cite[(3.1)]{FW}, with $d=4$, $k=2$, $b=16$,
$m=q^3$, $N=m^2$, $D=2^{\sqrt{\log m}}$ and binary logarithms.
In this proof write $P_{\rm sc}=mD^{2/(100\cdot16\cdot2)}$
for the precision, reserving $P$ for the comparison. Write
$\mathcal L=V_\Z^{\otimes2}$. In $\mathcal L/N\mathcal L$ let
$S$ be the kernel of reduction of the three chosen coordinates
modulo $q$. Its index is $m$. For any automorphic image $S'$
the quotient is $(\Z/q)^3$. The image of the saturated lattice of
any rational space of dimension at most two is generated by at
most two elements. Consequently $d_W(S')\ge q>D$ for every such
space, as required for $b_*=3$.

Use the character matrix \eqref{eq:cond} with $M=N$, $\beta=16$
and direction $h$. Fourier transformation on $S$ leaves blocks of
$m$ frequencies having the same restricted character. Two distinct
frequencies in a block differ by $N/q$ times an integral row
supported on the three coordinates with entries of magnitude $<q$.
By \eqref{eq:ram-gap} the nodes $f(h)$ have separation
$\gg |x_1|^2N/q^2$ and size $O(N)$. The remaining matrices are
Vandermonde matrices with rows divided by factorials up to $(m-1)!$.
The coefficient sum of a Lagrange numerator is at most
$(1+O(N))^{m-1}$ and its denominator has modulus at least one
for large $q$. Including the factorials and Fourier normalizations
gives $O(m\log m)$ for both log norms. This verifies conditioning.

\smallskip
\noindent\emph{Fields and original shifts.}
Fix a number field $L_0$ containing $i$ and all the algebraic
data just chosen, with its place above $3$ induced by our
embedding. Take $L_N=L_0(\mu_N,B[N],B'[N])$. These fields are
totally imaginary and have polynomial degree and root discriminant
in $m$. Indeed their degree is bounded by the two torsion
representations and the cyclotomic one. Ramification is confined
to a fixed set of primes and $q$, so the different estimate of
\cite[Lemma 5.1]{FW} applies. The original grid is the product of
the two full $N$-torsion grids of the universal vector extensions.
The central one uses $B$ twice. The additive kernels have unique
division by $N$.

Take $J=\lceil mR^{40}\rceil$, where $R=2^{(\log\log m)^2}$
in the estimates below. We use only the unmarked elliptic factors
in \cite[Lemma 4.1]{FW}. In short Weierstrass coordinates their
chart generators are $\wp(z),\wp'(z),t'-\zeta_{\rm W}(z)$, with
$t'$ the vector coordinate on the Lie algebra and $\zeta_{\rm W}$
the Weierstrass zeta function. The character of either factor is
$\exp(Az+Bt')$ for coefficients of size $O(m)$ making it
periodic. After extracting $\exp(B(t'-\zeta_{\rm W}(z)))$ the
remaining elliptic function is holomorphic off the origin.
The Laurent truncation and rounding in that lemma apply separately
to the two factors. Multiplying the polynomials and taking total jets
of degree $<J$ gives the shift approximants with degree and joint
coefficient log size $mR^{O(1)}$. The precision exponents on the
two factors can be chosen to absorb the exact jet norms of the
other factor, of log size $O(J\log m)$, and the exceptional
fractions add. This gives the errors in \cite[Proposition 3.4(1)]{FW},
in particular rank fraction $O(R^{-30})$. Set blocks with either
projection at the origin to zero on both grids, at cost at most
$2/N^2$ in rank fraction.

In this example no simultaneous correction of the other rows is
necessary. Both curves are CM and have potentially good reduction
everywhere. The joint bound in \cite[\S7.4]{FW} applies to both.
For clarity, at infinity the nonzero grid has distance $\gg 1/N$
from the origin on the elliptic torus. At a finite place use a good
equation after local extension. A nonzero torsion point reducing
to the origin must lie over a prime $\ell\mid N$. Its parameter has
valuation at most $1/(\ell-1)$, normalized by $v(\ell)=1$, by
injectivity of the formal logarithm deeper in the disk. The vector
coordinate of an integral lift needs a correction of denominator at
most $N$ to make it torsion, and the change of charts adds a simple
pole. Changes of fixed good equations cost a fixed denominator.
Thus $cN^s$, for fixed positive integers $c,s$, clears all chart
values together and their archimedean sizes are polynomial in $N$.
At $3$ the nonzero projections stay off the origin. These bounds,
including the factorials for jets, give joint and local log size
$mR^{O(1)}$ for the original shifts.

\smallskip
\noindent\emph{Constant substitutes at the finite places.}
At a place over the fixed place above $3$, match the second
torsion labels by equal reduction and leave the first factor fixed.
Move the second curve from the central to the original one by
$t=a+u$, from $u=0$ to $u_*=-2a$. The transport on the product is
\[
    L_*(u)=1\oplus\bigl(L(a+u)L(a)^{-1}\bigr),\qquad
    L_*(u_*)^{-1}=1\oplus P=:B_* .
\]
Choose $|a|_3<\rho<1$. The explicit estimate after
\eqref{eq:ram-ode} bounds both matrices of transport and their
inverses on $|u|_3\le\rho$. This replaces the ordinary
Serre--Tate argument in \cite[\S7.3]{FW}.

Here are the remaining jet details. Use the algebraic horizontal
derivation $\partial$ in \cite[\S7.2]{FW}, with the first factor
constant. The short Weierstrass coordinates there come from the
translation $x\mapsto x+t/3$ and scaling $y\mapsto 2y$.
The corresponding changes of differential frames and their
inverses are bounded on the closed disk. We express all tangent
increments in the frame of \eqref{eq:ram-ode}. For an approximating
polynomial $f$ on the original grid hold its coefficients constant
in the short chart. For a retained torsion section $T(u)$ one has
\[
 \sum_{j\ge0}\frac{u^j}{j!}
 \mathcal J_{T(0),J}\bigl((\partial^j f)|_{0}\bigr)(\xi)
   =\mathcal J_{T(u),J} f(L_*(u)\xi).
\]
Here $\mathcal J$ is the Taylor polynomial under group translation
by the formal exponential, of total degree $<J$. The identity
follows by differentiating along horizontal torsion sections and
horizontal Lie increments, since the connection respects the group
law \cite[Theorem 3.4 and Proposition 3.5]{FM}.
The prime-to-three torsion sections lift uniquely over the formal
disk. Their short chart coordinates are bounded there uniformly in
$N$. Indeed the integral additive chart of \cite[\S7.3]{FW} uses
transition $1/s$ at the origin, $s=-x/y$, with first Weierstrass
coefficient $a_1=0$ in this family. The retained sections avoid that
origin. Passing to short coordinates costs only fixed denominators.

Let $H_f=mR^{O(1)}$ bound the degree and all local log coefficient
sizes of $f$. The right side has coefficient Gauss norm at $\rho$
at most $3^{O_\rho(H_f+J+1)}$. The invariant derivatives increase
degree by a bounded amount, their coefficients are bounded, and
the divided jet factorials cost at most $3^{J/2}$. Substitution of
$B_*\xi$ costs at most a further $3^{O(J)}$. Thus truncation at
$H=\lceil c'P_{\rm sc}\rceil$ and evaluation at $u_*$ give
entrywise error at most
\[
  3^{O_\rho(H_f+J+1)}
         (|u_*|_3/\rho)^{H+1}\le 2^{-30P_{\rm sc}}
\]
for a sufficiently large fixed $c'$, because $H_f+J=o(P_{\rm sc})$.
Use as the substitute the central jet of the truncated polynomial
with increment $B_*\xi$, reordered in the original labels.
It has algebraic coefficients because $P$ is algebraic by hypothesis.

The chart degree and joint log size of the substitute are
$P_{\rm sc}R^{O(1)}$ by \cite[\S7.4]{FW}. Indeed adjoining the
inverse discriminant makes each differentiation add bounded degree,
and for $s_0=H+H_f+J+2$ the factorials, fixed denominators and
torsion evaluations together cost $O(s_0\log(s_0 N))$ bits.
At any complex embedding $\sigma$ the function is a polynomial
in the central chart generators, with label increment
\[
 M_\sigma^{-1}\xi=
     (\Omega_{B^\sigma}^{-1}\oplus\Omega_{B^\sigma}^{-1})
          \sigma(B_*)\xi .
\]
Here $\Omega_{B^\sigma}$ is the central integration matrix in a
common marking of the two factors. Both matrix norms are bounded
independently of $m$. Outside tubes of radius $R^{-c''}$ about
the origins the generators have size $R^{O(1)}$ also on narrower
complex tubes. The omitted grid fraction after enlargement is
$O((R^{-c''}+N^{-1})^2)$ per factor, plus a cube boundary strip of
size $O(R^{-c''}+N^{-1})$. Taking $c''$ large gives the common
frequency boxes and all required precisions by
\cite[Lemma 4.2]{FW}. Label matching followed by $\sigma$ is
linear on torsion and common to all shifts. Each shift acts on its
own jet register. These are constant polynomial substitutes in the
terminology of \cite[Proposition 3.7]{FW}.

\smallskip
\noindent\emph{The two-dimensional space on the central grid.}
Take the constant polynomial tensor $H_{\dR}=e^{\otimes2}$. At
every embedding the transformed tensor is
\[
 (2\pi i M_\sigma^{-1})^{\otimes2}\sigma(H_{\dR})
     =(z_\sigma,z_\sigma)^{\otimes2},\qquad
 z_\sigma=2\pi i\,\Omega_{B^\sigma}^{-1}\sigma(v).
\]
The vector $z_\sigma$ belongs to one of the two Betti eigenlines of
$R_{\rm cm}^\sigma$. The squares of the two diagonal eigenlines span a
rational plane because the two lines are exchanged by the
nontrivial automorphism of $\Q(\sqrt{-3})$ in a rational marking. There are only finitely many such planes, since
the central marking can be fixed for each restriction to $L_0$.
All have dimension two, strictly below $b_*=3$. The index estimate
was uniform over every relabeling. All the hypotheses of
\cite[Proposition 3.7]{FW} are now satisfied with a dummy parameter
and no excluded nodes. That proposition forbids this tensor.
Hence $K$ cannot have algebraic entries. The antidiagonal
description gives the matching upper bound of one.
\end{proof}

Thus the algebraicity assertion of \cite[Example 7.1]{AF} is
incompatible with the cited tensor input. On the endomorphism
motive the periods of a special-fibre endomorphism are its
matrix coefficients in an algebraic de Rham basis
\cite[discussion preceding Example 5.13]{AF}. Passing to homology
transposes the action. In this example the CM field and its
translate by $F$ span the full endomorphism algebra: they have
zero intersection by the conjugation relation, and together have
dimension four. The field of all these coefficients therefore has
transcendence degree one. This conclusion uses the tensor argument,
whereas the discrepancy between the two logarithmic expressions
is elementary. Neither calculation is used in the proof of the
prime-to-$p$ Fermat classification.

\section*{AI disclosure}
The author reports that GPT-6.3 Astra produced the original result
and manuscript. Codex contributed the analysis of the ramified example
and the argument in the appendix. The proof, including that argument,
has not been formally verified and should be treated as unverified.

\end{document}